%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Double descent: exact window and sharp cliff},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 41A10, 31A15, 42C05, 62J05},
  pdfkeywords={double descent, polynomial regression, minimum-norm interpolation, potential theory, equispaced nodes, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\runin}[1]{\smallskip\noindent\textbf{#1}\enspace}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\input{numbers.gen.tex}

\title[Double descent: exact window and sharp cliff]{Double descent: exact window and sharp cliff}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{January 1, 2027}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $16$ of $16$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/double-descent-exact-window-and-sharp-cliff}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Fit a polynomial with $p$ coefficients by least squares to $n$ values of a real polynomial with uncorrelated mean-zero unit-variance noise, with smallest coefficient norm if $p>n$. Coefficients refer to orthonormal polynomials of the normalized Jacobi error weight, with exponents at least $-1/2$. The nodes are quantiles of a density $r\eta$, with $\eta$ the arcsine density and $r$ continuous on $[-1,1]$ and positive inside, at levels $i/(n-1)$ or $(i+\frac12)/n$, $0\le i<n$, by one rule for all $n$. For $p=\lfloor\gamma n\rfloor$ with fixed $\gamma>0$ the variance grows exponentially in $n$ exactly when $\min r<\gamma<\max r$; for $\gamma>\max r$ its limit is below one. An equilibrium problem gives the rate, largely known for $p<n$. We find the limiting squared bias for $\gamma\ge1$ outside a countable set if $r$ is locally H\"older continuous inside. For equispaced nodes including $\pm1$ the cliff is at $p=\lfloor\frac\pi2n-Cn^{1/3}(\log n)^{2/3}\rfloor$: the variance tends to infinity if $C>(9\pi/128)^{1/3}$ and to a limit below one if $C<(9\pi/128)^{1/3}$. Lean~4 proves these theorems. Companion page and archive: \url{https://mathdiscoveries.org/results/double-descent-exact-window-and-sharp-cliff}.
\end{abstract}

\maketitle

\section{When does a polynomial fit explode?}\label{sec:intro}
Fit $p$ polynomial coefficients to $n$ noisy values, minimizing the coefficient norm among exact fits for $p>n$. Accuracy may collapse near $p=n$ and recover as $p$ grows (double descent)~\cite{belkin,hastie}. For features with i.i.d.\ standardized entries that have a finite moment of order above four, the noise amplification has a finite limit at every fixed ratio $p/n\ne1$~\cite{hastie}. For polynomials at fixed nodes it grows exponentially in $n$ on an interval of fixed ratios, unless the nodes follow the arcsine density. We locate the interval and its upper transition and compute the rate.

\runin{Setting.} Let $\eta(x)=1/(\pi\sqrt{1-x^2})$ on $(-1,1)$, the arcsine density. A \emph{design density} is a function $\rho=r\eta$ with $\int_{-1}^1\rho=1$, where $r$ is continuous on $[-1,1]$ and positive on $(-1,1)$. Let $\gamma_-$ and $\gamma_+$ be the minimum and the maximum of $r$ on $[-1,1]$. Since $\int r\eta=1=\int\eta$, we have $0\le\gamma_-\le1\le\gamma_+$, with strict inequalities at $1$ unless $\rho=\eta$. Let $R(x)=\int_{-1}^x\rho$. For $n\ge2$ the nodes $x_0<\dots<x_{n-1}$ in $[-1,1]$ are exact quantiles of $\rho$, by one rule for all $n$. The closed rule is $R(x_i)=i/(n-1)$, and then we put $N=n-1$. The open rule is $R(x_i)=(i+\frac12)/n$, with $N=n$. Equispaced nodes $x_i=-1+2i/(n-1)$ follow the closed rule with $\rho=\frac12$. For them $r(x)=\frac\pi2\sqrt{1-x^2}$, $\gamma_-=0$ and $\gamma_+=\pi/2$.

The error is measured with a Jacobi weight $w(x)=c(1-x)^\alpha(1+x)^\beta$, where $\alpha,\beta\ge-\frac12$ and $\int w=1$, for example the Chebyshev weight $\eta$ or the Legendre weight $\frac12$. Let $\phi_0,\phi_1,\dots$ be the orthonormal polynomials in $L^2(w)$, $\deg\phi_k=k$, with positive leading coefficients, and $\|\cdot\|_w$ the norm. For $p\ge1$ let $A=(\phi_k(x_i))_{i<n,\,k<p}$ and let $A^+$ be its Moore--Penrose pseudoinverse. The data are $y_i=f(x_i)+\varepsilon_i$ with a real polynomial $f$ and real noise of mean zero and covariance $\sigma^2I$. On a probability space square integrability implies integrability. The fit $\hat f=\sum_{k<p}(A^+y)_k\phi_k$ is the least squares fit for $p\le n$ and the interpolant with the smallest coefficient norm for $p\ge n$. We call $V(n,p)=\|A^+\|_F^2$ the variance and $B(n,p;f)=\|f-\mathbb E\hat f\|_w^2$ the squared bias. As $\mathbb E|A^+\varepsilon|^2=\sigma^2\|A^+\|_F^2$,
\begin{equation}\label{eq:risk}
 \mathbb E\|f-\hat f\|_w^2=B(n,p;f)+\sigma^2V(n,p).
\end{equation}

\begin{theorem}\label{thm:main}
Let $\rho$ be a design density, let the nodes follow either rule, and let $w$ be a weight as above.
\begin{itemize}
\item[(a)] For every fixed $\gamma>0$ the limit $\Lambda(\gamma)=\lim_{n\to\infty}\tfrac1n\log V(n,\lfloor\gamma n\rfloor)\ge0$ exists. It depends only on $\rho$ and $\gamma$, and it is positive exactly for $\gamma_-<\gamma<\gamma_+$.
\item[(b)] For equispaced nodes the window in \textup{(a)} is $(0,\pi/2)$. Put $W_n=n^{1/3}(\log n)^{2/3}$ and $C_*=(9\pi/128)^{1/3}=\val{cstar}\ldots$ If $C>C_*$, then $V(n,p_n)\to\infty$ for all integer sequences with $n\le p_n\le\frac\pi2n-CW_n$ for all large $n$. If $C<C_*$, there is $b<1$ such that $V(n,p_n)\le b$ for all large $n$ whenever $p_n\ge\frac\pi2n-CW_n$ for all large $n$.
\end{itemize}
\end{theorem}
For equispaced nodes the worst ratio is $p=n$, with rate $2\log2$, and by (b) the variance drops from large values to values below one at $p=\frac\pi2n-(C_*+o(1))W_n$.

\runin{Where the window comes from.} For $p>n$, $V$ sums the minimum squared norms $\|q_i\|_w^2$ for $\deg q_i<p$, $q_i(x_j)=\delta_{ij}$. At most $p-n$ zeros remain free. For fixed $\gamma\ge\gamma_+$ we can place them to obtain limiting density $\gamma\eta$ (mass $1/n$ per zero) and a subexponential upper bound on $\|q_i\|_\infty$. For fixed $1<\gamma<\gamma_+$ there are nodes $x_i$ forcing exponential growth of $\|q_i\|_\infty$. Optimal placement leads to equilibrium with lower constraint $\rho$ (upper for $p<n$).

\runin{Earlier work.} For $p<n$, up to powers of $n$, $V$ is the largest $\|Q\|_\infty^2$ with $\deg Q<p$ and $|Q(x_i)|\le1$. For equispaced nodes Rakhmanov used an upper constraint~\cite[Section 4.2]{rakhmanov} and Kuijlaars found the exact rate~\cite[Theorem 1.1]{kuijlaars}, announced in~\cite{platte}. For general node densities the rate for $p<n$, and with it the lower end of the window, follows from a theorem of Beckermann and Saff~\cite{beckermann}, where we did not check one hypothesis for the open rule. Our proof covers both rules. At $p=n$ the Lebesgue bounds before~\cite[Theorem 2.2]{demanet} give the rate $2\log2$ on the closed equispaced grid by~\eqref{eq:norms} and the trace bounds in Section~\ref{sec:rate}. For the square Chebyshev matrix $T$ and Lebesgue constant $L$, one may retain the polynomial upper factor there and weaken the lower bound to $L\le n\|T^{-1}\|_2\le\sqrt n\,\kappa_2(T)$ by Cauchy--Schwarz and the constant column.

Erd\H os, Kro\'o and Szabados characterized interpolation at degree $\le n(1+\varepsilon)$ for every $\varepsilon>0$ with errors of the order of best approximation~\cite{szabados}. Their criterion bounds local angular density and requires gaps $\ge c/n$, the latter automatic here since $r\le\gamma_+$. See also bounded interpolation~\cite[Theorem 1.1]{chandra} and sampling on the circle~\cite[Theorem 5]{ortega}. For one data vector on equispaced nodes,~\cite[Proposition 6.12]{gutierrez} gives the ratio $\pi/2$. For equispaced nodes and $1<\gamma<\pi/2$ our extremal density follows from~\cite[Theorem 4.1]{kessinger}. Wein and Wojtowytsch treat fixed data as $p\to\infty$~\cite[Theorem 3.1]{wein} and report double descent, as does Trefethen~\cite{trefethen}. For Fourier features at regular points aliasing explains which part of a signal survives~\cite[Section 4]{muthukumar}. If $\rho=w=\eta$, the $\phi_k$ are cosines and our limits can be found by the same count, as in the proof of Proposition~\ref{prop:example}. In general the local ratio varies with $x$.

Our unpublished studies give Proposition~\ref{prop:example} for $\rho=w=\eta$. For equispaced nodes their results include, for our Jacobi weights, the rate and its $3/2$ power law at $\pi/2$, the bias limit for fixed $\gamma\ge1$ and the variance limit for fixed $\gamma>\pi/2$, including its right limit $V_+$ as $\gamma\downarrow\pi/2$. Convergence at $\gamma=\pi/2$ follows here from Corollary~\ref{cor:equi} with $C=0$. New here to our knowledge are, for general node densities, the exponential rate for $p>n$ with the exact window $(\gamma_-,\gamma_+)$ and the limits of variance and bias, and moreover the sharp cliff.
\section{The rate, the limits and the cliff}\label{sec:results}
For a measurable $h$ on $(-1,1)$ with $0\le h\le C\eta$ for some $C$ let $U^h(z)=\int_{-1}^1\log|z-t|\,h(t)\,dt$, a continuous function on $\mathbb C$. An \emph{extremal density} $h_\gamma$ for $\gamma>0$ is such a function $h$ with $\int h=\gamma$ and
\begin{itemize}
\item for $\gamma>1$: $h\ge\rho$ a.e., and $U^h$ equals its maximum over $[-1,1]$ at almost every point where $h>\rho$,
\item for $\gamma<1$: $h\le\rho$ a.e., and $U^h$ equals its minimum over $[-1,1]$ at almost every point where $h<\rho$,
\item for $\gamma=1$: $h=\rho$.
\end{itemize}

\begin{proposition}\label{prop:extremal}
Let $\rho$ be a design density. For each $\gamma>0$ an extremal density $h_\gamma$ exists and is unique up to null sets. If $\gamma<\gamma'$, then $h_\gamma\le h_{\gamma'}$ a.e. If $\gamma\le\gamma_-$ or $\gamma\ge\gamma_+$, then $h_\gamma=\gamma\eta$ a.e.
\end{proposition}
\begin{theorem}\label{thm:rate}
For nodes and weights as in Theorem~\ref{thm:main} and every fixed $\gamma>0$, $\frac1n\log V(n,\lfloor\gamma n\rfloor)$ tends to $\Lambda(\gamma)=2(\max U^{h_\gamma}-\min U^{h_\gamma})$, with both extrema over $[-1,1]$. For fixed $\gamma>0$, $\lfloor\gamma n\rfloor\ge1$ eventually, even if $\gamma<1$.
\end{theorem}
\begin{proposition}\label{prop:shape}
$\Lambda$ is continuous on $(0,\infty)$ and positive exactly on $(\gamma_-,\gamma_+)$. It increases strictly on $[\gamma_-,1]\cap(0,1]$ and decreases strictly on $[1,\gamma_+]$. So its maximum is $\Lambda(1)=2(\max U^\rho-\min U^\rho)$, and $\Lambda=0$ identically if and only if $\rho=\eta$.
\end{proposition}
\begin{proposition}\label{prop:duality}
Write $\Lambda_\rho$ for $\Lambda$. If $c_0>\gamma_+$, then $\rho^*=(c_0\eta-\rho)/(c_0-1)$ is a design density, and $\Lambda_\rho(\gamma)=(c_0-1)\Lambda_{\rho^*}(\frac{c_0-\gamma}{c_0-1})$ for $0<\gamma<c_0$.
\end{proposition}
We call $r$ \emph{peaked} if it is even, nonincreasing on $[0,1]$ and not constant. Then $\gamma_+=r(0)$ and $\gamma_-=r(1)$. It has a \emph{power peak} $(q,\kappa)$, with real $q,\kappa>0$, if it is peaked and $(r(0)-r(x))/x^q\to\kappa$ as $x\downarrow0$. For $a,b\in[0,1]$ let
\[
\begin{aligned}
 G(a)&=\frac2\pi\int_0^{\pi/2}r(a\sin s)\,ds,\\
 H(b)&=\frac2\pi\int_0^{\pi/2}r\bigl(\sqrt{b^2+(1-b^2)\sin^2s}\bigr)ds,
\end{aligned}
\]
and $m_q=\frac2\pi\int_0^{\pi/2}\sin^qs\,ds$.

\begin{theorem}\label{thm:explicit}
Let $r$ be peaked. For $\gamma\in(1,\gamma_+)$ there is exactly one $a(\gamma)\in(0,1)$ with $G(a(\gamma))=\gamma$, and for $\gamma\in(\gamma_-,1)$ exactly one $b(\gamma)\in(0,1)$ with $H(b(\gamma))=\gamma$. Moreover
\begin{equation}\label{eq:explicit}
\begin{aligned}
 \Lambda(\gamma)&=2\int_\gamma^{\gamma_+}\operatorname{artanh}a(s)\,ds,&&1<\gamma<\gamma_+,\\
 \Lambda(\gamma)&=2\int_{\gamma_-}^{\gamma}\operatorname{arcosh}\frac1{b(s)}\,ds,&&\gamma_-<\gamma<1.
\end{aligned}
\end{equation}
\end{theorem}
\begin{proposition}\label{prop:closing}
For a power peak $(q,\kappa)$, as $\gamma\uparrow\gamma_+$,
\begin{equation}\label{eq:closing}
 \Lambda(\gamma)=(1+o(1))\,\frac{2q}{q+1}(\kappa m_q)^{-1/q}(\gamma_+-\gamma)^{1+1/q}.
\end{equation}
\end{proposition}

\begin{corollary}\label{cor:uniform}
If $\rho=\frac12$, then $G(a)=\int_0^{\pi/2}\sqrt{1-a^2\sin^2s}\,ds$, $H(b)=\sqrt{1-b^2}$ and $\Lambda(1)=2\log2$.
\end{corollary}
\begin{corollary}\label{cor:semicircle}
If $\rho(x)=\frac2\pi\sqrt{1-x^2}$, then $\gamma_-=0$, $\gamma_+=2$, $\Lambda(1)=2$, and $\Lambda(\gamma)=2(\sqrt u-(1-u)\operatorname{artanh}\sqrt u)$ with $u=\min(\gamma,2-\gamma)$ for $0<\gamma<2$, $\gamma\ne1$.
\end{corollary}
For $\rho=\frac12$, $\Lambda(\gamma)=(1+\gamma)\log(1+\gamma)+(1-\gamma)\log(1-\gamma)$ for $0<\gamma<1$, which is twice the constant of Kuijlaars. For $1<\gamma<\frac\pi2$ the rate involves a complete elliptic integral. At $\gamma=\frac54$ and $\frac32$ the rates are $\val{lam_a}$ and $\val{lam_b}$, to three decimals, and near the upper end $\Lambda(\gamma)\sim\frac43\sqrt{8/\pi}\,(\frac\pi2-\gamma)^{3/2}$.

\runin{Above the window.} Let $v$ be the continuous function on $[1,\infty)$ that is linear on each $[m,m+1]$ and has $v(m)=1/m$ for integers $m\ge1$.

\begin{theorem}\label{thm:above}
For nodes and weights as above and every fixed $\gamma>\gamma_+$, $V(n,\lfloor\gamma n\rfloor)\to\int_{-1}^1v(\gamma/r(x))w(x)\,dx<1$. As $\gamma\downarrow\gamma_+$ the limit tends to $V_+=\int_{-1}^1v(\gamma_+/r(x))w(x)\,dx$, with $V_+<1$ if $\rho\ne\eta$ and $V_+=1$ if $\rho=\eta$.
\end{theorem}
Near $x$ the nodes look like an arithmetic progression, and with $m=\gamma/r(x)$ almost every frequency modulo one is used $\lfloor m\rfloor$ or $\lfloor m\rfloor+1$ times. The mean of the reciprocals is $v(m)$.

\runin{The bias.} For $\gamma\ge1$ let $\Theta_\gamma=h_\gamma/\rho$, and let $\mathcal E$ be the set of \emph{exceptional} ratios, the $\gamma>1$ for which $\Theta_\gamma/2$ is an integer on a set of positive measure. For a real polynomial $f$ put
\begin{equation}\label{eq:Blim}
 B_\gamma(f)=\int_{-1}^1f^2\Bigl(1-\frac1{1+2\lfloor \Theta_\gamma/2\rfloor}\Bigr)w\,dx .
\end{equation}
Only $-1<x<1$ matters in these integrals. There $r,\rho>0$, so $\gamma/r\ge1$ for $\gamma\ge\gamma_+$. The bias denominator is a positive odd integer.

\begin{theorem}\label{thm:bias}
Let $r$ be locally H\"older continuous on $(-1,1)$.
\begin{itemize}
\item[(a)] For every fixed $\gamma\ge1$ outside $\mathcal E$ and every real polynomial $f$, $B(n,\lfloor\gamma n\rfloor;f)\to B_\gamma(f)$.
\item[(b)] $B_\gamma(f)$ is nondecreasing in $\gamma\ge1$ and, as a function on $[1,\infty)$, continuous at every $\gamma\notin\mathcal E$. Also $B_1(f)=0$.
\item[(c)] Let $\gamma>\gamma_+$ and $\gamma\notin\mathcal E$. Then $B_\gamma(f)=0$ for all real polynomials $f$ if and only if $\gamma\le2\gamma_-$.
\end{itemize}
\end{theorem}

\begin{proposition}\label{prop:except}
For every design density $\mathcal E$ is at most countable. It is empty if $\rho$ is real analytic on $(-1,1)$ and $r$ is peaked, in particular for $\rho=\frac12$.
\end{proposition}
\begin{proposition}\label{prop:example}
If $\rho=w=\eta$, then $2\in\mathcal E$ and $B_2(1)=\frac23$, and for every $n\ge2$ the squared bias $B(n,2n;1)$ is $\frac23$ under the closed rule and $0$ under the open rule.
\end{proposition}
So at an exceptional ratio the limit can depend on the rule and differ from $B_\gamma(f)$. For equispaced nodes $\gamma_-=0$, so for $f=1$ the limiting bias is positive at every $\gamma>\pi/2$.

\runin{The cliff.} For a power peak $(q,\kappa)$ and $n\ge2$ let $W_n=n^{1/(q+1)}(\log n)^{q/(q+1)}$ and $C_*=(\frac{q+1}{2q})^{q/(q+1)}(\kappa m_q)^{1/(q+1)}$.
\begin{theorem}\label{thm:near}
Let $r$ be peaked. There is a constant $C$, depending only on $\rho$, $w$ and the rule, with $|\log V(n,p)-n\Lambda(p/n)|\le C\log n$ for all $n\ge2$ and integers $p$ with $n\le p\le\gamma_+n$.
\end{theorem}
\begin{theorem}\label{thm:cliff}
Let $r$ have a power peak $(q,\kappa)$, and let $p_n\ge1$ be integers with $p_n\ge n$ for all large $n$, $p_n/n\to\gamma_+$ and $(\gamma_+n-p_n)/W_n\to T\in[-\infty,\infty]$.
If $T<C_*$, then $V(n,p_n)\to V_+<1$. If $C_*\le T<\infty$, then $\log V(n,p_n)/\log n\to(T/C_*)^{1+1/q}-1$. If $T=\infty$, then $\log V(n,p_n)/\log n\to\infty$.
\end{theorem}

\begin{corollary}\label{cor:equi}
For equispaced nodes $W_n$ and $C_*$ are those of Theorem~\ref{thm:main}, and $\val{cstar}<C_*<0.6045$. Along $p_n=\lfloor\frac\pi2n-CW_n\rfloor$ with fixed real $C$, $V(n,p_n)\to V_+$ if $C<C_*$ and $V(n,p_n)\to\infty$ if $C>C_*$.
\end{corollary}
For equispaced nodes $V_+=\val{vp_leg}$ for the Legendre weight and $V_+=\val{vp_che}$ for the Chebyshev weight, to three decimals. By~\eqref{eq:closing} $n\Lambda(p/n)$ is of order $\log n$ when $\gamma_+n-p$ is of order $W_n$. There only $n^{o(1)}$ directions carry the growth, with weight $1/N\sim1/n$ in $V$, so the variance leaves $V_+$ when $n\Lambda(p/n)/\log n$ exceeds one by a fixed margin.
\section{Extremal densities}\label{sec:extremal}
\runin{Conventions.} $C,c>0$ may vary independently of $n$. $\mathcal P_d$ consists of complex polynomials of degree $\le d$. A \emph{density} is a measurable $0\le h\le C\eta$ on $(-1,1)$. We identify densities equal a.e., take $\log 0=-\infty$ in sums and fill removable singularities by continuity. We use $U^h$ for all real $h\in L^{3/2}(-1,1)$, such as densities and their differences. The Green function $g$ of $\mathbb C\setminus[-1,1]$ with pole at infinity, extended by $0$, satisfies $U^\eta=g-\log2$. For a finite union $S\subset[-1,1]$ of nondegenerate intervals let $\omega_S\in L^{3/2}(-1,1)$ be the Lebesgue density of its equilibrium measure and $g_S$ its Green function, so $U^{\omega_S}=g_S+\log\operatorname{cap}S$. As the $L^3$-norm of $\log|z-t|-\log|z'-t|$ in $t\in\mathbb R$ is at most $C|z-z'|^{1/3}$ by scaling, H\"older's inequality gives, with $C$ depending on $\|h\|_{3/2}$,
\begin{equation}\label{eq:holder}
 |U^h(z)-U^h(z')|\le C|z-z'|^{1/3}.
\end{equation}

\begin{lemma}\label{lem:vertical}
Let $x$ be a Lebesgue point of a density $h$. As $\tau\downarrow0$, $U^h(x+t+iy)-U^h(x+t)=\pi h(x)|y|+o(\tau)$ uniformly in $|t|,|y|\le\tau$.
\end{lemma}
\begin{proof}
The difference of potentials is $\int h(u)k_y(x+t-u)\,du$ with $k_y(s)=\frac12\log(1+y^2/s^2)$ and $\int_{\mathbb R}k_y=\pi|y|$. Let $M\ge2$. As $k_y\le2y^2/(u-x)^2$ where $|u-x|>M\tau$, this part is at most $C\tau/M+C\tau^2$, also with $h(x)$ in place of $h$. On the rest $h(x+\tau s)\to h(x)$ in $L^2(|s|\le M)$, so replacing $h$ by $h(x)$ costs $o(\tau)$. Let $M\to\infty$.
\end{proof}

\runin{Existence.} Let $\gamma>1$ and $C_1>\max(\gamma,\gamma_+)$. The set $\mathcal K$ of all $h$ with $\rho\le h\le C_1\eta$ and $\int h=\gamma$ is nonempty, convex and weakly compact in $L^{3/2}$, and by~\eqref{eq:holder} weak convergence implies uniform convergence of the potentials on $[-1,1]$. So $-\int U^hh$ has a minimizer $h$ on $\mathcal K$, which maximizes $\int U^hh'$ over $h'\in\mathcal K$. Hence there is a real $l$ with $U^h\ge l$ a.e.\ on $\{h>\rho\}$ and $U^h\le l$ a.e.\ on $\{h<C_1\eta\}$. Suppose that the maximum of $U^h$ over $[-1,1]$, at $x_0$ say, is larger than $l$. Then $h=C_1\eta$ a.e.\ near $x_0$. The function $U^h-U^{\gamma\eta}$ is harmonic off $[-1,1]$, also at infinity, and equals $U^h+\gamma\log2$ on $[-1,1]$, so it has its maximum over the sphere at $x_0$. But near $x_0$ it is subharmonic and not constant, as its Laplacian is $2\pi(C_1-\gamma)\eta\,dx$ on the real line, a contradiction. Hence $U^h=l$ a.e.\ on $\{h>\rho\}$ is the maximum, and $h$ is extremal. For $\gamma<1$ minimize over $0\le h\le\rho$, $\int h=\gamma$, and argue in the same way with a minimum of $U^h$.

\runin{Uniqueness.} Let $h,h'$ be extremal for the same $\gamma>1$. As $U^h$ is maximal where $h>\rho$, $\int U^h(h-h')\ge0$, and likewise $\int U^{h'}(h'-h)\ge0$. So the logarithmic energy $-\int U^{h-h'}(h-h')$ is at most $0$. As $h-h'$ has total mass zero, this forces $h=h'$ a.e. For $\gamma<1$ use $\rho-h$.

\runin{Notation.} Let $L_\gamma=U^{h_\gamma}$. For $\gamma>1$ let $l_\gamma=\max_{[-1,1]}L_\gamma$ and $D_\gamma=l_\gamma-L_\gamma$. For $\gamma<1$ let $l_\gamma=\min_{[-1,1]}L_\gamma$ and $D_\gamma=L_\gamma-l_\gamma$. For $\gamma=1$ we use either convention, according to the side considered. So $\Lambda(\gamma)=2\max_{[-1,1]}D_\gamma$ in Theorem~\ref{thm:rate}. If $\gamma\ge\gamma_+$ or $\gamma\le\gamma_-$, then $\gamma\eta$ satisfies the constraint and has constant potential on $[-1,1]$, so $h_\gamma=\gamma\eta$.

\begin{lemma}\label{lem:mono}
(a) Let $1\le\gamma_1<\gamma_2$ and $F=D_{\gamma_1}-D_{\gamma_2}$ on $\mathbb C$. Then $F\ge(\gamma_2-\gamma_1)g$, $h_{\gamma_1}\le h_{\gamma_2}$ a.e., and $h_{\gamma_2}-h_{\gamma_1}\ge(\gamma_2-\gamma_1)\eta$ a.e.\ on $\{h_{\gamma_1}>\rho\}$.

(b) Let $0<\gamma_1<\gamma_2\le1$ and $F=D_{\gamma_2}-D_{\gamma_1}$ on $\mathbb C$. Then $F\ge(\gamma_2-\gamma_1)g$ and $h_{\gamma_1}\le h_{\gamma_2}$ a.e.

(c) A.e., $\rho\le h_\gamma\le\max(\rho,\gamma\eta)$ for $\gamma\ge1$, and $\min(\rho,\gamma\eta)\le h_\gamma\le\rho$ for $\gamma\le1$.
\end{lemma}
\begin{proof}
Write $h_j,L_j,l_j$ for $\gamma_j$. (a) $-F=L_1-L_2-(l_1-l_2)$ is continuous and tends to $-\infty$ at infinity. On the closed support of $h_2-\rho$ we have $L_2=l_2$ and $L_1\le l_1$, so $-F\le0$. Elsewhere $h_2=\rho\le h_1$, so $-F$ is subharmonic. Hence $F\ge0$. Now $F-(\gamma_2-\gamma_1)g$ is harmonic off $[-1,1]$, bounded near infinity and equal to $F$ on $[-1,1]$, so it is nonnegative. At almost every $x$ with $h_1(x)>\rho(x)$ we have $L_1(x)=l_1$, so $F(x)=0$, and Lemma~\ref{lem:vertical} gives $\pi(h_2-h_1)(x)y+o(y)=F(x+iy)\ge(\gamma_2-\gamma_1)\pi\eta(x)y+o(y)$ as $y\downarrow0$. Elsewhere $h_1=\rho\le h_2$.

(b) Argue in the same way with the closed support $S_1$ of $\rho-h_1$, off which $h_1=\rho\ge h_2$, and with the set $\{h_2<\rho\}$.

(c) Let $\gamma>1$. $F=L_\gamma-U^{\gamma\eta}$ is harmonic off $[-1,1]$, also at infinity, and equals $L_\gamma+\gamma\log2$ on $[-1,1]$. So its maximum over $\mathbb C$ is attained where $L_\gamma=l_\gamma$, and at almost every $x$ with $h_\gamma(x)>\rho(x)$ Lemma~\ref{lem:vertical} gives $0\ge\pi(h_\gamma-\gamma\eta)(x)y+o(y)$. For $\gamma<1$ replace the maximum by the minimum.
\end{proof}

\begin{proof}[Proof of Propositions~\ref{prop:extremal}, \ref{prop:shape} and~\ref{prop:duality}]
The first is now clear, passing through $\rho$ if $\gamma<1<\gamma'$.

\emph{Continuity.} If $\gamma'\to\gamma$, then $\int|h_{\gamma'}-h_\gamma|=|\gamma'-\gamma|\to0$ by monotonicity, so $L_{\gamma'}\to L_\gamma$ uniformly on $[-1,1]$, as in~\eqref{eq:holder}. Hence $\Lambda$ is continuous. For monotone sequences
\begin{equation}\label{eq:cont}
 h_{\gamma'}\to h_\gamma\quad\text{a.e. as }\gamma'\to\gamma .
\end{equation}

\emph{Positivity.} $\Lambda(\gamma)=0$ if and only if $L_\gamma$ is constant on $[-1,1]$. Then $L_\gamma-U^{\gamma\eta}$ is constant on $[-1,1]$, harmonic elsewhere and $0$ at infinity, so it vanishes and $h_\gamma=\gamma\eta$. By the constraint $\gamma\notin(\gamma_-,\gamma_+)$. The converse was noted above.

\emph{Strict monotonicity.} Let $1\le\gamma_1<\gamma_2$ and $\Lambda(\gamma_2)>0$. Let $D_{\gamma_2}$ be maximal over $[-1,1]$ at $x$. By Lemma~\ref{lem:mono}(a) $D_{\gamma_2}\le D_{\gamma_1}$. If these were equal at $x$, both would be positive near $x$, so $h_{\gamma_1}=h_{\gamma_2}=\rho$ a.e.\ near $x$, and $F\ge0$ would be harmonic near $x$ with $F(x)=0$. So $F=0$ near $x$, against $F\ge(\gamma_2-\gamma_1)g$. So $\Lambda(\gamma_1)>\Lambda(\gamma_2)$. Lemma~\ref{lem:mono}(b) gives the other side.

\emph{Duality.} $r^*=(c_0-r)/(c_0-1)$ is continuous and positive with $\int r^*\eta=1$. Let $\gamma^*=(c_0-\gamma)/(c_0-1)$ and $k=(c_0\eta-h_\gamma)/(c_0-1)$, so $\int k=\gamma^*$ and $U^k=(-c_0\log2-L_\gamma)/(c_0-1)$ on $[-1,1]$. Let $\gamma>1$. Then $0\le k\le\rho^*$, since $\rho\le h_\gamma\le\max(\rho,\gamma\eta)\le c_0\eta$, and where $k<\rho^*$, that is $h_\gamma>\rho$, $L_\gamma$ is maximal and $U^k$ minimal. So $k$ is the extremal density of $\rho^*$ for $\gamma^*$. The case $\gamma<1$ is the same with reversed signs, and $k=\rho^*$ for $\gamma=1$. The formula for $U^k$ gives the claim.
\end{proof}

\section{Explicit rates}\label{sec:explicit}
Let $r$ be peaked, and let $dr^-$ and $dG^-$, $dH^-$ be the positive measures $-dr$, $-dG$, $-dH$ on $[0,1]$.

\runin{The functions $G$ and $H$.} They are continuous and nonincreasing, $G(0)=r(0)$, $H(1)=r(1)$ and $G(1)=H(0)=\int r\eta=1$. If $G(a_1)=G(a_2)$ with $0<a_1<a_2$, then $r(x)=r(xa_1/a_2)$ for $0\le x\le a_2$. Iterating, $r=r(0)$ on $[0,a_2]$ and $G(a_2)=\gamma_+$. So $G$ takes each value in $(1,\gamma_+)$ exactly once. In the same way, with $1-x^2$ in place of $x$, $H$ takes each value in $(\gamma_-,1)$ exactly once.

\runin{Equilibrium measures.} For $0<b\le1$, $\omega_{[-b,b]}(x)=1/(\pi\sqrt{b^2-x^2})$ on $|x|<b$ and $g_{[-b,b]}(x)=\operatorname{arcosh}(|x|/b)$ for real $|x|\ge b$. For $0\le a<1$ let $\Sigma_a=\{a\le|x|\le1\}$, the preimage of $[a^2,1]$ under $z\mapsto z^2$. So $\omega_{\Sigma_a}(x)=|x|/(\pi\sqrt{(x^2-a^2)(1-x^2)})$ for $a<|x|<1$, and $g_{\Sigma_a}(z)=\frac12g_{[a^2,1]}(z^2)$. On $|x|\le a$ this is largest at $0$, with the value $\frac12\operatorname{arcosh}\frac{1+a^2}{1-a^2}=\operatorname{artanh}a$.

\begin{proof}[Proof of Theorem~\ref{thm:explicit} and Proposition~\ref{prop:closing}]
We write $h_\gamma$ as an integral of equilibrium measures, as Buyarov and Rakhmanov did for external fields~\cite[Theorem 3]{martinez}. \emph{The case $\gamma>1$.} We claim that $\int_1^{\gamma_+}\omega_{\Sigma_{a(s)}}(x)\,ds=\eta(x)(r(0)-r(x))$ for $0<|x|<1$.
Let $x>0$. Substituting $b=a(s)$, the left side is $\eta(x)\int\varphi\,dG^-$ with $\varphi(b)=x/\sqrt{x^2-b^2}$ for $b<x$ and $\varphi(b)=0$ otherwise. By the definition of $G$ the integral is $\frac2\pi\int dr^-(t)\int_{\sin s\ge t}\varphi(t/\sin s)ds$. For $t\ge x$ the inner integral is $0$. For $t<x$ it is $\int_0^{c_0}x(x^2-t^2-x^2c^2)^{-1/2}dc=\frac\pi2$, with $c=\cos s$ and $c_0$ the zero of the root. This gives $r(0)-r(x)$.

Let $1<\gamma<\gamma_+$, $a=a(\gamma)$ and
\begin{equation}\label{eq:h1}
 h=\rho+\int_1^\gamma\omega_{\Sigma_{a(s)}}ds=\gamma_+\eta-\int_\gamma^{\gamma_+}\omega_{\Sigma_{a(s)}}ds .
\end{equation}
Then $\rho\le h\le\gamma_+\eta$ and $\int h=\gamma$. As $a(s)$ decreases, $h=\rho$ on $|x|\le a$. On $[-1,1]$, by Fubini's theorem, $U^h=\mathrm{const}-\int_\gamma^{\gamma_+}g_{\Sigma_{a(s)}}ds$. For $\gamma\le s<\gamma_+$ we have $\Sigma_a\subset\Sigma_{a(s)}$, so $U^h$ has its maximum on all of $\Sigma_a\supset\{h>\rho\}$. So $h=h_\gamma$. All integrands are largest at $0$, which gives the first line of~\eqref{eq:explicit}.

\emph{The case $\gamma<1$.} Put $b(s)=1$ for $0<s\le\gamma_-$. This part contributes $r(1)\eta$. For $0<|x|<1$ use $dH^-$ as above, with $t=\sqrt{1-(1-b^2)\cos^2s}$ and $u=\sin s$. For $t>|x|$ the integral of $(t^2-x^2-(1-x^2)u^2)^{-1/2}$ from zero to the positive root of the radicand is $\pi/(2\sqrt{1-x^2})$. Smaller $t$ give no contribution. Integrating against $2\,dr^-(t)/\pi^2$ adds $(r(x)-r(1))\eta(x)$, so $\int_0^1\omega_{[-b(s),b(s)]}ds=\rho$. Let $\gamma_-<\gamma<1$, $b=b(\gamma)$ and $k=\int_0^\gamma\omega_{[-b(s),b(s)]}ds$. Then $0\le k\le\rho$, $\int k=\gamma$ and $k=\rho$ for $|x|>b$. The potential $U^k=\mathrm{const}+\int_0^\gamma g_{[-b(s),b(s)]}ds$ is minimal on $[-b,b]$. So $k=h_\gamma$, and $U^k(1)-U^k(0)=\int_0^\gamma\operatorname{arcosh}(1/b(s))ds$ is the oscillation. The integrand vanishes for $s\le\gamma_-$.

\emph{The closing exponent.} With a power peak $\gamma_+-G(a)=\kappa m_qa^q(1+o(1))$ as $a\downarrow0$, and $r<r(0)$ on $(0,1]$. So, as $s\uparrow\gamma_+$, $a(s)=((\gamma_+-s)/(\kappa m_q))^{1/q}(1+o(1))$. As $\operatorname{artanh}a=a(1+o(1))$, integration gives~\eqref{eq:closing}.
\end{proof}

\begin{proof}[Proof of Corollaries~\ref{cor:uniform} and~\ref{cor:semicircle}]
For $\rho=\frac12$, with $b(s)=\sqrt{1-s^2}$ we have $\operatorname{arcosh}(1/b(s))=\operatorname{artanh}s$, so $\Lambda(\gamma)=2\int_0^\gamma\operatorname{artanh}s\,ds$ for $0<\gamma<1$, tending to $2\log2=\Lambda(1)$.

For the second, $r(x)=2(1-x^2)$, $G(a)=2-a^2$ and $H(b)=1-b^2$. For $1<\gamma<2$, $\Lambda=2\int_0^{\sqrt u}2b\operatorname{artanh}b\,db$ with $u=2-\gamma$, and for $0<\gamma<1$ the same with $u=\gamma$. The integral gives $2$ at $u=1$.
\end{proof}
\section{The exponential rate}\label{sec:rate}
\runin{Tools.} Let $\|q\|_\infty=\max_{[-1,1]}|q|\ge\|q\|_w$. Conversely, since $\max_{[-1,1]}|\phi_k|\le C(k+1)^C$~\cite{szego},
\begin{equation}\label{eq:norms}
 \|q\|_\infty\le Cn^C\|q\|_w,\qquad q\in\mathcal P_d,\ d\le Cn .
\end{equation}
$A$ has rank $\min(n,p)$. For $p\ge n$ let $Q_i\in\mathcal P_{p-1}$ be the polynomial of least norm with $Q_i(x_j)=\delta_{ij}$. Its coefficients are $A^+e_i$, so $V(n,p)=\sum_i\|Q_i\|_w^2=\operatorname{tr}(AA^T)^{-1}$. For $p\le n$, $V=\operatorname{tr}(A^TA)^{-1}$, so $S\le V\le pS$, where $S$ is the maximum of $\|q\|_w^2/\sum_i|q(x_i)|^2$ over $0\ne q\in\mathcal P_{p-1}$.
The number of nodes in $[-1,x]$ is $nR(x)+O(1)$, uniformly in $x$. An interval of length $d$ has $\rho$-mass at most $C\sqrt d$, so distances between nodes are at least $cn^{-2}$. The gaps between neighbouring nodes, and those to $\pm1$, tend to $0$ uniformly.

\begin{lemma}\label{lem:product}
Let $h$ be a density and let $t_1,\dots,t_m\in[-1,1]$, depending on $n$, satisfy $|\#\{j:t_j\le x\}-n\int_{-1}^xh|\le C_0$ for all $x\in[-1,1]$. Then $\sum_j\log|z-t_j|\le nU^h(z)+C\log n$ for $|z|\le2$ and $n\ge2$.
If $|z-t_j|\ge n^{-4}$ for all $j$, then also $\sum_j\log|z-t_j|\ge nU^h(z)-C\log n$. Here $C$ depends only on $C_0$ and the constant in $h\le C\eta$.
\end{lemma}
\begin{proof}
Let $f(t)=\max(\log|z-t|,-4\log n)$. Its total variation on $[-1,1]$ is at most $C\log n$, and integration by parts gives $|\sum_jf(t_j)-n\int fh|\le C\log n$. Moreover $0\le n\int(f-\log|z-t|)h\,dt\le C$ by H\"older's inequality, as the integrand vanishes for $|t-\operatorname{Re}z|\ge n^{-4}$. Finally $\log|z-t_j|\le f(t_j)$, with equality if $|z-t_j|\ge n^{-4}$.
\end{proof}
The nodes satisfy the hypothesis with $h=\rho$, also without a bounded number of them. Put $\omega_n(z)=\prod_i(z-x_i)$.

\begin{lemma}\label{lem:growth}
Let $\gamma>1$. If $u\in\mathcal P_d$ with $d\le\gamma n$ vanishes at all nodes, then $|u(z)|\le Cn^C\|u\|_\infty\exp(n(L_\gamma(z)-l_\gamma))$ for $|z|\le2$ and $n\ge2$.
\end{lemma}
\begin{proof}
For bounded $n$ the Bernstein--Walsh inequality suffices, so let $n$ be large. Let $u=\omega_nQ$, so $\deg Q\le(\gamma-1)n$, and let $\nu=h_\gamma-\rho$, $M=\|u\|_\infty$ and $S$ the closed support of $\nu$. First, $|Q(x)|\le Cn^CMe^{-nU^\rho(x)}$ for $x\in[-1,1]$. If $|x-x_i|\ge n^{-4}$ for all $i$, this follows from Lemma~\ref{lem:product}. Otherwise $|x-x_i|<n^{-4}$ for one $i$. On the circle $|z-x_i|=n^{-4}$ we have $|u(z)|\le Me^{\gamma ng(z)}\le CM$ by the Bernstein--Walsh inequality and $n|U^\rho(z)-U^\rho(x)|\le C$ by~\eqref{eq:holder}. So the bound holds there by Lemma~\ref{lem:product}, and at $x$ by the maximum principle for $Q$. On $S$ we have $U^\rho=l_\gamma-U^\nu$, so $\log|Q|-nU^\nu\le\log M-nl_\gamma+C\log n$ there. The left side is subharmonic off $S$, upper semicontinuous up to $S$, and bounded above near infinity since $\deg Q\le n\int\nu$. So the inequality holds on $\mathbb C$. Add the upper bound for $\log|\omega_n(z)|$ from Lemma~\ref{lem:product}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rate} for $\gamma>1$]
Let $p=\lfloor\gamma n\rfloor>n$, $m=p-n$ and $\nu=h_\gamma-\rho$.

\emph{Upper bound.} Let $\int_{-1}^{y_j}\nu=(\gamma-1)(j-\frac12)/m$ for $1\le j\le m$. Move each $y_j$ by at most $2n^{-4}$ to a point $y_j'\in[-1,1]$ at distance at least $n^{-4}$ from all nodes. As $|m-n(\gamma-1)|\le1$ and an interval of length $4n^{-4}$ contains $O(1)$ of the $y_j$, the $y_j'$ satisfy the hypothesis of Lemma~\ref{lem:product} for $\nu$. Let $r_n(x)=\prod_j(x-y_j')$ and let $q_i\in\mathcal P_{p-1}$ be $r_n(x)\prod_{j\ne i}(x-x_j)$ divided by its value at $x_i$. Then $q_i(x_j)=\delta_{ij}$, and $|q_i(x)|\le Cn^Ce^{n(L_\gamma(x)-L_\gamma(x_i))}\le Cn^Ce^{n\Lambda(\gamma)/2}$ on $[-1,1]$. So $V\le\sum_i\|q_i\|_w^2\le Cn^Ce^{n\Lambda(\gamma)}$.

\emph{Lower bound.} Let $L_\gamma$ have its minimum over $[-1,1]$ at $x^\circ$ and let $x_i$ be the node nearest to $x^\circ$. Then $u(z)=(z-x_i)Q_i(z)$ vanishes at all nodes, has degree at most $p$, $u'(x_i)=1$ and $\|u\|_\infty\le Cn^C\|Q_i\|_w$. By Cauchy's estimate on $|z-x_i|=1/n$ and Lemma~\ref{lem:growth},
\begin{equation}\label{eq:cauchy}
 1\le Cn^C\|Q_i\|_w\exp\bigl(n(\max_{|z-x_i|=1/n}L_\gamma(z)-l_\gamma)\bigr).
\end{equation}
The maximum tends to $L_\gamma(x^\circ)=l_\gamma-\Lambda(\gamma)/2$. So $V\ge\|Q_i\|_w^2\ge e^{n(\Lambda(\gamma)-o(1))}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rate} for $\gamma\le1$]
Let $p=\lfloor\gamma n\rfloor$, $k=h_\gamma$, $l=\min_{[-1,1]}L_\gamma$ and $T_j=N\int_{-1}^{x_j}k$. Select node $0$ and every $x_j$ for which an integer lies in $(T_{j-1},T_j]$. As $k\le\rho$, $T_j-T_{j-1}\le1$, so the selected nodes, between $p$ and $p+C$ in number, satisfy the hypothesis of Lemma~\ref{lem:product} for $k$. If $x_j$ is not selected, then $k<\rho$ on a subset of $(x_{j-1},x_j)$ of positive measure, so $L_\gamma=l$ somewhere there. So $L_\gamma(x_j)\to l$ uniformly for these nodes.

For the upper bound take $p$ selected nodes. Lagrange interpolation there and Lemma~\ref{lem:product} give for $q\in\mathcal P_{p-1}$ $|q|\le Cn^Ce^{n\Lambda(\gamma)/2}\max_i|q(x_i)|$ on $[-1,1]$. So $V\le pS\le Cn^Ce^{n\Lambda(\gamma)}$. For the lower bound let $L_\gamma(x')=l$, with $x'$ in the closed support of $\rho-k$ if $\gamma<1$. By Lemma~\ref{lem:mono}(c) $k>0$ a.e., so we can delete $O(1)$ selected nodes that tend to $x'$ and keep $p-1$. The monic $q$ with these zeros has $|q|\le e^{n(l+o(1))}$ at the other nodes. For $\epsilon>0$ fix an interval $[c,d]\subset(-1,1)$ with $L_\gamma\ge\max L_\gamma-\epsilon$ on it. There $|q|\ge e^{n(\max L_\gamma-2\epsilon)}$ off a set of measure at most $2n^{-3}$. So $V\ge S\ge e^{n(\Lambda(\gamma)-5\epsilon)}$ for large $n$. This also proves Theorem~\ref{thm:main}(a).
\end{proof}

\section{The variance above the window}\label{sec:above}
Let $M_n=\frac1NAA^T$, which is invertible for $p\ge n$.

\begin{lemma}\label{lem:selberg}
If $\gamma>\gamma_+$ and $p=\lfloor\gamma n\rfloor$, then $M_n\ge cI$ for all large $n$.
\end{lemma}
\begin{proof}
First let $w=\eta$, so $\phi_0=1$ and $\phi_k(\cos\theta)=\sqrt2\cos k\theta$ for $k\ge1$. Write $x_i=\cos\theta_i$ with $\theta_i\in[0,\pi]$. For real $c$ we have $|A^Tc|^2=\sum_{|k|\le p-1}|\sum_\theta b_\theta e^{ik\theta}|^2$, where $\theta$ runs over the points $\pm\theta_i$ of the circle, with $b_\theta=c_i/2$ if $0<\theta_i<\pi$ and $b_\theta=c_i$ otherwise. So $\sum|b_\theta|^2\ge\frac12|c|^2$. Spread evenly over both half circles, $\rho\,dx$ has density $r(\cos\theta)/2\pi\le\gamma_+/2\pi$, and neighbouring points enclose mass $1/(2N)$. So their distance is at least a fraction $\Delta=1/(2N\gamma_+)$ of the circle. Selberg's minorant of the indicator of $[-(p-1),p-1]$ has integral $2(p-1)-1/\Delta$ and a Fourier transform supported in $[-\Delta,\Delta]$~\cite{montgomery,vaaler}. By Poisson summation $|A^Tc|^2\ge(2(p-1)-1/\Delta)\sum|b_\theta|^2$, so $\lambda_{\min}(AA^T)\ge p-1-N\gamma_+\ge cn$.
For general $w$ we have $w\le C\eta$, and $c^TAA^Tc$ is the supremum of $|\sum_ic_iq(x_i)|^2/\|q\|_w^2$ over $0\ne q\in\mathcal P_{p-1}$, so at least $1/C$ times that for $\eta$.
\end{proof}

In the rest of this section $p=p_n\ge n$, $p_n/n\to\gamma\ge1$ and $K_p(x,y)=\sum_{k<p}\phi_k(x)\phi_k(y)$. Section~\ref{sec:cliff} uses $\gamma=\gamma_+$. We use three facts.

(J1) $\phi_k(x)^2w(x)\le C\eta(x)$ for all $k$ and $|x|<1$~\cite{emn}.

(J2) $\phi_k(\cos\theta)=(\pi w(\cos\theta)\sin\theta/2)^{-1/2}\cos((k+\tau)\theta-\tau')+O(1/(k+1))$ uniformly for $\theta$ in compact subsets of $(0,\pi)$, with $\tau,\tau'$ depending on $\alpha,\beta$ (Darboux, see~\cite{szego}).

(J3) For $x\ne y$, $|K_p(x,y)|\le(|\phi_p(x)\phi_{p-1}(y)|+|\phi_{p-1}(x)\phi_p(y)|)/|x-y|$, by the Christoffel--Darboux formula, whose recurrence coefficient is at most $1$.

Let $x\in(-1,1)$, $m=\gamma/r(x)>1$ and $x_i\to x$ with $i=i_n$.

\begin{lemma}\label{lem:toeplitz}
For fixed integers $j\ne k$, $(M_n)_{i+j,i+k}\to T_{jk}=\frac{\rho(x)}{w(x)}\frac{\sin\pi m(j-k)}{\pi(j-k)}$, and $(M_n)_{i+j,i+j}\to T_{jj}=\frac{\rho(x)}{w(x)}m$.
\end{lemma}
\begin{proof}
For $x_{i+j}=\cos\theta$ and $x_{i+k}=\cos\theta'$, $\theta-\theta'=-\pi(j-k)(1+o(1))/(Nr(x))$. By (J2), $K_p(\cos\theta,\cos\theta')$ is $(1+o(1))/(\pi w(x)\sin\theta)$ times $\sum_{k'<p}\cos((k'+\tau)(\theta-\theta'))$, up to $O(\log(p+1))$. Divide by $N$ and use $p/N\to\gamma$ and $1/(\pi\sin\theta)\to\eta(x)$.
\end{proof}
The symbol of $T$ is $\frac{\rho(x)}{w(x)}N_m(\xi)$ with $N_m(\xi)=\#\{k\in\mathbb Z:|\xi+k|<m/2\}$. On $(0,1)$ $N_m$ is a.e.\ $\lfloor m\rfloor+1$ on a set of measure $m-\lfloor m\rfloor$ and $\lfloor m\rfloor$ on the rest. So $T$ is bounded and invertible on $\ell^2(\mathbb Z)$, and $(T^{-1})_{00}=\frac{w(x)}{\rho(x)}\int_0^1N_m(\xi)^{-1}d\xi=\frac{w(x)}{\rho(x)}v(m)$.

\begin{lemma}\label{lem:diag}
Let $t_0=(T^{-1})_{00}$. (a) $\liminf(M_n^{-1})_{ii}\ge t_0$. (b) Let $\mu_0>0$ be fixed and let $\Pi_n$ be the spectral projection of $M_n$ for eigenvalues below $\mu_0$. Then $\limsup((1-\Pi_n)M_n^{-1})_{ii}\le t_0$.
\end{lemma}
\begin{proof}
(a) For finitely supported real $c$ on $\mathbb Z$ with $c_0\ne0$, placed at the indices $i+j$, $(M_n^{-1})_{ii}\ge c_0^2/(c^TM_nc)\to c_0^2/\langle c,Tc\rangle$. Let $c\to T^{-1}e_0$.

(b) Let $\epsilon>0$ and let $u$ be real and finitely supported with $|Tu-e_0|\le\epsilon$ and $|\langle u,Tu\rangle-t_0|\le\epsilon$. Let $s\ge1$ be an integer with $2s\ge\max(\alpha,\beta)+\frac12$, $p'=p-2s$, $D(y)=((1-y^2)/(1-x_i^2))^s$, $q=\frac1N\sum_ju_jK_{p'}(x_{i+j},\cdot)$ and $\tilde q=qD\in\mathcal P_{p-1}$. The proof of Lemma~\ref{lem:toeplitz} also holds for $p'$, even if $p'<n$. So $N\|q\|_w^2\to\langle u,Tu\rangle$. By (J3) and (J1) $N\int_{|y-x|>\delta}|q|^2w\,dy\le C/(N\delta^2)$ for fixed small $\delta$, and $|D-1|\le C\delta$ for $|y-x|\le\delta$ and large $n$. So $N\|\tilde q\|_w^2\to\langle u,Tu\rangle$. Let $d_l=\tilde q(x_l)-\delta_{il}$. For fixed $R_0$ the sum of $d_l^2$ over $|l-i|\le R_0$ tends to at most $|Tu-e_0|^2\le\epsilon^2$. By (J3) and (J1) $|\tilde q(x_l)|$ is at most $C_u/|l-i|$ at the further nodes in a fixed compact neighbourhood of $x$ and, by the choice of $s$, at most $C_u/N$ at all others. So $\limsup|d|\le\epsilon$. The least squared norm of a polynomial in $\mathcal P_{p-1}$ with values $y$ at the nodes is $|M_n^{-1/2}y|^2/N$, and $\tilde q$ has the values $e_i+d$. So $|M_n^{-1/2}(e_i+d)|^2\le N\|\tilde q\|_w^2$. Since $|(1-\Pi_n)M_n^{-1/2}d|\le\mu_0^{-1/2}|d|$, the number $((1-\Pi_n)M_n^{-1})_{ii}=|(1-\Pi_n)M_n^{-1/2}e_i|^2$ has limsup at most $((t_0+\epsilon)^{1/2}+\mu_0^{-1/2}\epsilon)^2$. Let $\epsilon\to0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:above}]
Let $\gamma>\gamma_+$ and $p=\lfloor\gamma n\rfloor$. By Lemma~\ref{lem:selberg} the $(M_n^{-1})_{ii}$ are bounded and $\Pi_n=0$ for small $\mu_0$ and large $n$. So Lemma~\ref{lem:diag} gives $(M_n^{-1})_{ii}\to\frac w\rho(x)v(\gamma/r(x))$ whenever $x_{i_n}\to x\in(-1,1)$. As $x_{\lfloor tN\rfloor}\to R^{-1}(t)$ for $t\in(0,1)$, bounded convergence and the substitution $t=R(x)$ show that $V=\frac1N\sum_i(M_n^{-1})_{ii}$ tends to $\int v(\gamma/r)w$. It is below $1$, as $v<1$ on $(1,\infty)$. As $\gamma\downarrow\gamma_+$ it tends to $V_+$. If $\rho\ne\eta$, then $r<\gamma_+$ on a nonempty open set and $V_+<1$. If $\rho=\eta$, $V_+=v(1)=1$.
\end{proof}
\section{The bias}\label{sec:bias}
Now $r$, hence $\rho$, is locally H\"older continuous on $(-1,1)$. By Lemma~\ref{lem:mono} $\Theta_\gamma=h_\gamma/\rho\ge1$ a.e.\ for $\gamma\ge1$. For $c>1$ the sets $\{\Theta_\gamma=c\}\subset\{h_\gamma>\rho\}$, $\gamma>1$, are disjoint up to null sets by Lemma~\ref{lem:mono}(a), so only countably many have positive measure. So $\mathcal E$ is at most countable, also without the H\"older condition. If $\gamma=1$, then $B=0=B_1(f)$ for $n>\deg f$. \emph{From now on $\gamma>1$ is fixed}, $p=\lfloor\gamma n\rfloor>\max(n,\deg f)$, $h=h_\gamma$ and $m=\Theta_\gamma$.

\runin{Projection.} Let $\mathcal N_{n,p}$ be the space of all $u\in\mathcal P_{p-1}$ that vanish at all nodes, of dimension $p-n$, and $P$ the orthogonal projection of $L^2(w)$ onto it. As $A^+A$ is the orthogonal projection onto $(\ker A)^\perp$, $f-\mathbb E\hat f=Pf$ and $B(n,p;f)=\|Pf\|_w^2$.

\runin{Phases.} Let $s_n=NR$ for the closed rule and $s_n=NR-\frac12$ for the open rule. The nodes are exactly the points where $s_n$ is an integer. For real $\xi$ let $e_\xi=\exp(2\pi i\xi s_n)$. Substituting $t=R(x)$, the Riemann--Lebesgue lemma gives $\int be_k\,dx\to0$ for $b\in L^1(-1,1)$ and $0\ne k\in\mathbb R$.

\runin{Counting.} Call $\xi$ \emph{admissible} if $m(x)/2\pm\xi\notin\mathbb Z$ for a.e.\ $x$. All but countably many $\xi$ are admissible. For admissible $\xi$ put $\mathcal K_\xi(x)=\{k\in\mathbb Z:|k+\xi|<m(x)/2\}$ and $J_\xi=\#\mathcal K_\xi$, and let $d_\xi=1-1/J_\xi$ where $|\xi|<m/2$ and $d_\xi=0$ elsewhere. Since $m\ge1$, a.e.\ $J_\xi\ge1$ and $\mathcal K_\xi(x)$ consists of consecutive integers. The number $\xi=0$ is admissible if and only if $\gamma\notin\mathcal E$. Then $J_0=1+2\lfloor m/2\rfloor$ almost everywhere, so $B_\gamma(f)=\int f^2d_0w$.

\runin{Bernstein's inequality inside.} Let $I'$ be a compact interval inside the interior of a compact interval $I''\subset(-1,1)$. Scaling $\int_{-1}^1(1-y^2)|q'|^2\le d(d+1)\int_{-1}^1|q|^2$ for $q\in\mathcal P_d$ gives, for $d\le Cn$, $\int_{I'}|q'|^2\le Cn^2\int_{I''}|q|^2$ and $\int_{I'}|q''|^2\le Cn^4\|q\|_w^2$.

\begin{lemma}\label{lem:weak}
Let $\xi$ be admissible and $u_n\in\mathcal N_{n,p}$ with $\|u_n\|_w\le C$, for $n$ in an infinite set along which $u_n\overline{e_{\xi+k}}\to a_k$ weakly in $L^2(w)$ for every $k\in\mathbb Z$. Then (a) for a.e.\ $x$, $a_k(x)=0$ for $k\notin\mathcal K_\xi(x)$ and $\sum_{k\in\mathcal K_\xi(x)}a_k(x)=0$, and (b) $\liminf\|u_n\|_w^2\ge\int\sum_k|a_k|^2w\,dx$.
\end{lemma}
\begin{proof}
(a) Let $K_1\le K_2$ be integers, $\delta>0$, and let $E$ be the set of $x$ with $K_2+1+\xi\ge\frac{m(x)}2+\delta$ and $1-K_1-\xi\ge\frac{m(x)}2+\delta$. We show $\sum_{k=K_1}^{K_2}a_k=0$ a.e.\ on $E$. If $\mathcal K_\xi(x)=\{k_1,\dots,k_2\}$, then for a.e.\ such $x$, by admissibility, $x$ lies in a set $E$ of this kind, with a rational $\delta$, for all $K_1\le k_1$ and $K_2\ge k_2$. So differences of these identities give (a).

\emph{Set-up.} By Egorov's theorem it is enough to prove the zero-sum identity a.e.\ on compact sets $G\subset E$, $G\subset(-1,1)$, on which the $o(\tau)$ of Lemma~\ref{lem:vertical} for $h$ is uniform. Let $\beta_1\in(0,1]$ be a H\"older exponent of $\rho$ on a compact interval $G_1\subset(-1,1)$ with $G$ in its interior. Choose $e_0\in(0,1)$ with $(1-e_0)(1+\beta_1)>1$, and put $\mathsf T=n^{-1+e_0}$ and $\mathsf T'=\mathsf T\log n$. Then, for $x\in G$ and $|t|\le4\mathsf T'$,
\begin{equation}\label{eq:linear}
 s_n(x+t)=\hat s(t)+O(\epsilon_n),\quad \hat s(z)=s_n(x)+N\rho(x)z,
\end{equation}
with $\epsilon_n=n\mathsf T'^{1+\beta_1}\to0$. Moreover there are $\upsilon_n\to0$ with $|u_n(x+t+iy)|\le Cn^C\exp(n(\pi h(x)+\upsilon_n)|y|)$ for $x\in G$ and $|t|,|y|\le2\mathsf T'$. By Lemmas~\ref{lem:growth} and~\ref{lem:vertical} and~\eqref{eq:norms} the subharmonic function $\log|u_n(x+t+iy)|-C\log n-n\pi h(x)y$ is at most $0$ for $y=0$ and at most $n\upsilon_n'\mathsf T'$ in the rectangle $|t|\le4\mathsf T'$, $0\le y\le4\mathsf T'$, with $\upsilon_n'\to0$ uniformly on $G$. The harmonic measure of its three other sides from a point with $|t|,y\le2\mathsf T'$ is at most $Cy/\mathsf T'$.

\emph{A local functional.} Let $\chi(z)=(\mathsf T\sqrt\pi)^{-1}\exp(-z^2/\mathsf T^2)$ and, for $x\in G$, let $\mathcal J_n(x)$ be the integral of $u_n(x+t)\chi(t)\sum_{k=K_1}^{K_2}\overline{e_{\xi+k}(x+t)}$ over $|t|\le\mathsf T'$.
We show $\mathcal J_n\to0$ in $L^1(G)$. Let $\hat{\mathcal J}_n$ be the same integral with $\hat s(t)$ for $s_n(x+t)$. By~\eqref{eq:linear} and Fubini's theorem $\int_G|\mathcal J_n-\hat{\mathcal J}_n|\le C\epsilon_n\int_{G_1}|u_n|\to0$. Choose $t_\pm$ within $1/(N\rho(x))$ of $\pm\mathsf T'$ with $\hat s(t_\pm)\in\frac12+\mathbb Z$. In $\hat{\mathcal J}_n$, replacing the limits $\pm\mathsf T'$ by $t_\pm$ costs at most $Cn^Ce^{-(\log n)^2/4}$. With $Y(z)=u_n(x+z)\chi(z)e^{-2\pi i\xi\hat s(z)}$ and $Q=e^{2\pi i\hat s}$ the integrand is now the entire function $Y\sum_kQ^{-k}=(YQ^{-K_2}-YQ^{1-K_1})/(1-Q)$. Integrate it over the path $\Gamma_+$ from $t_-$ up to $t_-+i\mathsf T$, across to $t_++i\mathsf T$ and down to $t_+$.

The numerator of the second term is at height $y$, by the local growth estimate and the definition of $E$, at most
$Cn^C|\chi|e^{-2\pi\delta N\rho(x)y+o(n)y}\le Cn^C|\chi|e^{-cny}$ in modulus. On the vertical sides $Q<0$, so $|1-Q|\ge1$, and $\chi$ is tiny. On the top $|Q|\le\frac12$ and $e^{-cn\mathsf T}=e^{-cn^{e_0}}$. So this contribution tends to $0$ uniformly on $G$.

For the first term we move to the mirror image $\Gamma_-$ of $\Gamma_+$. There $|1-Q|\ge|Q|/2$ and $|Q|=e^{2\pi N\rho(x)|y|}$, so the term is at most $2|u_n\chi|e^{-2\pi(K_2+1+\xi)N\rho(x)|y|}$, and its integral tends to $0$ in the same way. We cross the points $\lambda\in(t_-,t_+)$ with $\hat s(\lambda)\in\mathbb Z$, which are simple zeros of $1-Q$ with derivative $-2\pi iN\rho(x)$. So $\hat{\mathcal J}_n(x)=(N\rho(x))^{-1}\sum_\lambda Y(\lambda)+o(1)$, uniformly on $G$. By~\eqref{eq:linear} there is a node within $C\epsilon_n/n$ of $x+\lambda$. As $u_n$ vanishes there, $|u_n(x+\lambda)|\le C\epsilon_nn^{-1}\sup|u_n'|$ over the interval $I_\lambda$ of length $1/n$ about $x+\lambda$. The $I_\lambda$ overlap at most $C$ times and $\sup_I|v|\le|I|^{-1}\int_I|v|+\int_I|v'|$. So $(N\rho(x))^{-1}\sum_\lambda|Y(\lambda)|$ is at most $C\epsilon_nn^{-2}$ times the integral of $(n|u_n'|+|u_n''|)(x+t)\mathsf T^{-1}e^{-t^2/(2\mathsf T^2)}$ over $|t|\le2\mathsf T'$. By the interior Bernstein bound the integral of this bound over $G$ is at most $C\epsilon_n$. So $\hat{\mathcal J}_n$ and $\mathcal J_n$ tend to $0$ in $L^1(G)$.

For bounded measurable $b$ on $G$, $\int_Gb\mathcal J_n=\int u_n\sum_k\overline{e_{\xi+k}}\,b_n\,dy$ with $b_n(y)=\int_Gb(x)\chi(y-x)1_{|y-x|\le\mathsf T'}dx$. As $b_n\to b1_G$ in $L^2$ with supports in $G_1$, where $w$ is bounded above and below, the right side tends to $\int_Gb\sum_ka_k$. So this is $0$, which is the zero-sum identity.

(b) Let $b_k$ be continuous with compact support in $(-1,1)$, for $k$ in a finite set. By the Riemann--Lebesgue lemma $\|\sum_kb_ke_{\xi+k}\|_w^2\to\int\sum|b_k|^2w$. So $0\le\|u_n-\sum_kb_ke_{\xi+k}\|_w^2$ gives $\liminf\|u_n\|_w^2\ge2\operatorname{Re}\int\sum a_k\overline{b_k}w-\int\sum|b_k|^2w$. Let $b_k\to a_k$ and let the finite set increase to $\mathbb Z$.
\end{proof}

\begin{lemma}\label{lem:upper}
Let $\xi$ be admissible, $F\in L^2(w)$ real, $u_n=P(Fe_\xi)$, $\Phi_n=\|u_n\|_w^2$ and $\Phi=\int F^2d_\xi w\,dx$. (a) $\limsup\Phi_n\le\Phi$. (b) If $|\xi|<\frac12$ and $\Phi_n\to\Phi$ along a subsequence, then along it $\|u_n-v_n\|_w\to0$ with $v_n=F(e_\xi-J_\xi^{-1}\sum_{k\in\mathcal K_\xi}e_{\xi+k})$.
\end{lemma}
\begin{proof}
Pass to a subsequence with $\Phi_n\to\beta$, the limsup in (a) or $\Phi$ in (b), and $u_n\overline{e_{\xi+k}}\to a_k$ weakly for all $k$. As $\Phi_n=\langle Fe_\xi,u_n\rangle_w$, $\beta=\int F\overline{a_0}w$. If $|\xi|\ge m/2$ or $J_\xi=1$, then $a_0=0=d_\xi$ by Lemma~\ref{lem:weak}(a). Otherwise $a_0=-\sum_{k\ne0}a_k$ has $J-1$ terms, $J=J_\xi\ge2$, and by the Cauchy--Schwarz inequality $\sum_k|a_k|^2\ge|a_0|^2+\frac{|a_0|^2}{J-1}=\frac{|a_0|^2}{d_\xi}$.
With Lemma~\ref{lem:weak}(b) $\beta\ge\int_{d_\xi>0}|a_0|^2d_\xi^{-1}w$, so $\beta=|\int F\overline{a_0}w|\le\Phi^{1/2}\beta^{1/2}$. This is (a).

(b) Now $\beta=\Phi$, and $0\in\mathcal K_\xi$ a.e. Equality in the last step gives $a_0=Fd_\xi$ a.e., and equality in Cauchy--Schwarz above gives $a_k=-F/J$ for $0\ne k\in\mathcal K_\xi$ and $a_k=0$ off $\mathcal K_\xi$. So $a_k$ is the coefficient of $e_{\xi+k}$ in $v_n$. Truncating $F$ to a set where $J_\xi$ is bounded changes $v_n$ by an arbitrarily small amount in norm. So by weak convergence and the Riemann--Lebesgue lemma $\langle u_n,v_n\rangle_w$ and $\|v_n\|_w^2$ both tend to $\int F^2(d_\xi^2+(J-1)/J^2)w=\Phi$, and $\|u_n-v_n\|_w\to0$.
\end{proof}

\begin{lemma}\label{lem:trace}
Let $F=(\rho/w)^{1/2}$, $\Phi_n(\xi)=\|P(Fe_\xi)\|_w^2$ and $\Phi(\xi)=\int\rho d_\xi\,dx$. Then $\Phi_n\to\Phi$ in $L^1(-\tau,\tau)$ for every $\tau>0$, also if $\gamma\in\mathcal E$.
\end{lemma}
\begin{proof}
\emph{Total mass.} (Our earlier work has this step for $\rho=\frac12$, with $w^{-1/2}$ for $F$, which doubles the integrals.) For an orthonormal basis $(u_j)$ of $\mathcal N_{n,p}$ we have $\Phi_n(\xi)=\sum_j|\int\overline{u_j}(\rho w)^{1/2}e_\xi dx|^2$. Substituting $t=R(x)$, Plancherel's theorem in $\xi$ gives $\int_{\mathbb R}\Phi_n\,d\xi=\frac1N\sum_j\int|u_j|^2w\,dx=\frac{p-n}N\to\gamma-1$. For a.e.\ $x$ and a.e.\ $\xi_0\in(0,1)$ exactly $J=J_{\xi_0}(x)$ of the $\xi\in\xi_0+\mathbb Z$ have $|\xi|<m(x)/2$, each with $d_\xi(x)=1-1/J$, so $d_\xi(x)$ sums to $J-1$ over $\xi_0+\mathbb Z$. As $\int_0^1J_{\xi_0}(x)d\xi_0=m(x)$, $\int d_\xi(x)d\xi=m(x)-1$ and $\int\Phi\,d\xi=\int(h-\rho)=\gamma-1$.

\emph{Tails.} $\limsup_n\int_{|\xi|>X}\Phi_n\,d\xi\to0$ as $X\to\infty$: let $\epsilon>0$. By (J1) $K_p(x,x)\le Cn\eta/w$. Write $(w/\rho)^{1/2}=\psi+((w/\rho)^{1/2}-\psi)$ with $\psi\in C^1$ of compact support in $(-1,1)$ and $\int\frac\eta w(w^{1/2}-\psi\rho^{1/2})^2\le\epsilon$. By Plancherel's theorem the second part contributes at most $\frac2N\int K_p(x,x)((w/\rho)^{1/2}-\psi)^2\rho\le C\epsilon$. In the first part integrate by parts, $\int\overline{u_j}\psi\rho e_\xi=-(2\pi i\xi N)^{-1}\int(\overline{u_j}\psi)'e_\xi$. It contributes at most $C_\psi X^{-2}n^{-3}$ times the integral of $\sum_j(|u_j|^2+|u_j'|^2)$ over the support of $\psi$. These sums are at most those for $\phi_0,\dots,\phi_{p-1}$, so by the interior Bernstein bound the integral is at most $C_\psi n^3$. So the tail is at most $C\epsilon+C_\psi/X^2$.

\emph{Conclusion.} $0\le\Phi_n\le1$, and $\limsup\Phi_n\le\Phi$ a.e.\ by Lemma~\ref{lem:upper}(a), so $\int_{-X}^X\max(0,\Phi_n-\Phi)\to0$. By the two total masses $\int_{-X}^X(\Phi-\Phi_n)\le o(1)+\int_{|\xi|>X}\Phi_n$. Let $n\to\infty$ and then $X\to\infty$.
\end{proof} 

\begin{proof}[Proof of Theorem~\ref{thm:bias}]
(a) Let $\gamma>1$ and $\gamma\notin\mathcal E$. Lemma~\ref{lem:upper}(a) with $\xi=0$ and $F=f$ gives $\limsup B(n,p;f)\le B_\gamma(f)$. Let $B_\gamma(f)>0$, and let $n$ run along a set on which $B(n,p;f)$ tends to its liminf. Let $F=(\rho/w)^{1/2}$ and $\zeta>0$. As $f/F\in L^2(\rho\,dx)$, there is a real polynomial $q_0$ with $\int|q_0F-f|^2w\le\zeta$.

Let $0<\tau<\frac14$ with $\gamma'=\gamma-2\sqrt\tau>1$, and $p'=\lfloor\gamma'n\rfloor$. By Lemma~\ref{lem:trace} for $\gamma'$, along a subsequence $\Phi_n\to\Phi$ a.e.\ on $(-\tau,\tau)$. Take $\xi\in(-\tau,\tau)$, admissible for $\gamma'$, where this holds. Let $u_n$ be the projection of $Fe_\xi$ onto $\mathcal N_{n,p'}$ and $v_n$ as in Lemma~\ref{lem:upper}, for $\gamma'$. Then $\|u_n-v_n\|_w\to0$.

We remove the frequency $\xi$. Between multiples of $\pi$ the function $R(\cos\theta)$ has a derivative of absolute value $r(\cos\theta)/\pi\le\gamma_+/\pi$. So $\theta\mapsto e_{-\xi}(\cos\theta)$ is even, $2\pi$-periodic and Lipschitz with constant $2\tau\gamma_+n$. By Jackson's theorem there is $E_n\in\mathcal P_{\lceil\sqrt\tau n\rceil}$ with $|E_n-e_{-\xi}|\le C\sqrt\tau$ on $[-1,1]$, $C$ independent of $\tau$ and $n$. For large $n$, $y_n=q_0E_nu_n$ has degree at most $p-1$, so $y_n\in\mathcal N_{n,p}$. Moreover $\|y_n-z_n\|_w\le C_{q_0}\sqrt\tau+o(1)$ with $z_n=q_0e_{-\xi}v_n=q_0F(1-J_\xi^{-1}\sum_{k\in\mathcal K_\xi}e_k)$. As $0\in\mathcal K_\xi$, the Riemann--Lebesgue lemma gives with $d'=1-1/J_\xi$ that $\langle z_n,f\rangle_w\to\int q_0Ffd'w$ and $\|z_n\|_w^2\to\int q_0^2F^2d'w$.

Since $y_n\in\mathcal N_{n,p}$, $B(n,p;f)\ge|\langle f,y_n\rangle_w|^2/\|y_n\|_w^2$ if $y_n\ne0$. Let $\tau\downarrow0$. Then $\xi\to0$ and $\Theta_{\gamma'}\to \Theta_\gamma$ a.e.\ by~\eqref{eq:cont}, so $d'\to d_0$ a.e. So $\liminf B(n,p;f)$ is at least $(\int q_0Ffd_0w)^2/\int q_0^2F^2d_0w$ if the denominator is positive. As $\zeta\to0$, $q_0F\to f$ in $L^2(w)$, and this tends to $B_\gamma(f)>0$.

(b) If $\gamma\le\gamma'$, then $\Theta_\gamma\le \Theta_{\gamma'}$ a.e., so $B_\gamma(f)\le B_{\gamma'}(f)$. If $\gamma_0\notin\mathcal E$, then $\Theta_{\gamma_0}/2\notin\mathbb Z$ a.e., also for $\gamma_0=1$. So $\lfloor \Theta_\gamma/2\rfloor\to\lfloor \Theta_{\gamma_0}/2\rfloor$ a.e.\ as $\gamma\to\gamma_0$ monotonically, by~\eqref{eq:cont}, and dominated convergence applies.

(c) Here $\Theta_\gamma=\gamma/r$. If $\gamma\le2\gamma_-$, then $\Theta_\gamma/2\le1$ with equality only on a null set, so $B_\gamma(f)=0$. If $\gamma>2\gamma_-$, then $\Theta_\gamma/2>1$ on a nonempty open set, and $B_\gamma(1)>0$.
\end{proof}

\begin{proof}[Proof of Propositions~\ref{prop:except} and~\ref{prop:example}]
$\mathcal E$ was treated above. Let $\rho$ be real analytic, $r$ peaked, and suppose $h_\gamma=2j\rho$ on a set of positive measure, with an integer $j\ge1$ and $\gamma>1$. For $\gamma\ge\gamma_+$ analyticity gives $\gamma\eta=2j\rho$ everywhere, but $r$ is not constant. Let $\gamma<\gamma_+$ and $a=a(\gamma)$, so $h_\gamma=\rho$ on $|x|\le a$. By~\eqref{eq:h1}, for $a<x<1$, $h_\gamma(x)-\rho(x)$ is $\eta(x)$ times $\int_{(a,x)}x(x^2-b^2)^{-1/2}dG^-(b)$, and $h_\gamma(x)$ is $\eta(x)$ times $\gamma_+-\int_{[0,a]}x(x^2-b^2)^{-1/2}dG^-(b)$. The latter is real analytic, so $h_\gamma=2j\rho$ on $(a,1)$. The former tends to $0$ as $x\downarrow a$, as $G$ is $C^1$ on $[0,1)$. So $2j\rho(a)=\rho(a)$, which is false.

Now let $\rho=w=\eta$, $\gamma=2$, $f=1$ and $p=2n$. Then $h_2=2\eta$, $\Theta_2/2=1$, $2\in\mathcal E$ and $B_2(1)=\frac23$. Under the open rule the nodes are the zeros of the Chebyshev polynomial $\mathsf C_n$, so $\mathcal N_{n,p}=\mathsf C_n\mathcal P_{n-1}$ is orthogonal to $1$ and $B=0$. Under the closed rule the nodes in reverse order are $\cos(\pi i/N)$. There $\mathsf C_0,\dots,\mathsf C_N$ have independent value vectors, so $\mathcal N_{n,p}$ is spanned by $\mathsf C_j-\mathsf C_{j'}$ with $0\le j<j'\le2N+1$ and $j'\equiv\pm j\bmod 2N$. Only $1-\mathsf C_{2N}$ uses either index $0$ or $2N$, so it is orthogonal to the others. So $B=1/\|1-\mathsf C_{2N}\|_w^2=1/(1+\frac12)=\frac23$.
\end{proof}
\section{The cliff}\label{sec:cliff}
Let $r$ be peaked, so $\gamma_+=r(0)>1$. Constants depend only on $\rho$, $w$, the rule, their subscripts and later $T_0$. For $p\ge n$ put $\gamma=p/n$, which now varies with $n$.

\begin{proof}[Proof of Theorem~\ref{thm:near}]
Let $n\le p\le\gamma_+n$. By Lemma~\ref{lem:mono}(c) $h_\gamma\le\gamma_+\eta$, so the constants in~\eqref{eq:holder} and in Lemmas~\ref{lem:product} and~\ref{lem:growth} do not depend on $\gamma\in(1,\gamma_+]$. For $p=n$ Lemma~\ref{lem:growth} holds by Lemma~\ref{lem:product}, as $u$ is a multiple of $\omega_n$. Indeed, node separation $cn^{-2}$ lets us move a maximizer of $U^\rho$ within $[-1,1]$ by $O(n^{-4})$ to distance at least $n^{-4}$ from all nodes. This costs $O(1)$ in $nU^\rho$ by~\eqref{eq:holder}, giving $\log\|\omega_n\|_\infty\ge n\max U^\rho-O(\log n)$. So the construction in Section~\ref{sec:rate}, without the $y_j$ if $p=n$, gives $V\le Cn^Ce^{n\Lambda(p/n)}$. For the lower bound we claim that for $|x|\le\frac12$, $0\le L_\gamma(x)-L_\gamma(0)\le C(\gamma_+-\gamma)|x|$. By the potential formula in Section~\ref{sec:explicit} the difference is $\int_\gamma^{\gamma_+}(g_{\Sigma_{a(s)}}(0)-g_{\Sigma_{a(s)}}(x))ds$. Let $a=a(s)$. If $|x|\ge a$, the integrand is $\operatorname{artanh}a\le C|x|$. If $|x|<a$, then $g_{\Sigma_a}(x)=\operatorname{artanh}t$ with $t^2=(a^2-x^2)/(1-x^2)$. As $1-t^2=(1-a^2)/(1-x^2)$ and $t\ge\sqrt{a^2-x^2}$,
$0\le\operatorname{artanh}a-\operatorname{artanh}t
=\log\tfrac{1+a}{1+t}-\tfrac12\log(1-x^2)
\le a-t+Cx^2\le x^2/a+Cx^2\le C|x|$.
This proves the bound on $L_\gamma(x)-L_\gamma(0)$, for $\gamma=1$ and $\gamma_+$ by continuity. Some node has $|x_i|\le C/n$. Since $h_\gamma$ is bounded near $0$, $nL_\gamma\le nL_\gamma(0)+C$ on $|z-x_i|=1/n$. With this~\eqref{eq:cauchy} becomes $1\le Cn^C\|Q_i\|_we^{-n\Lambda(p/n)/2}$, so $V\ge cn^{-C}e^{n\Lambda(p/n)}$.
\end{proof}

From now on $r$ has a power peak $(q,\kappa)$, so $c|x|^q\le\gamma_+-r(x)\le C|x|^q$ for $|x|\le1$.
Fix $T_0>0$. All estimates are uniform for integers $p$ with $0\le s:=\gamma_+n-p\le T_0W_n$ as $n\to\infty$. Put $\ell_j=n^{-1/(q+1)}(\log n)^j$ for $j=1,2$. By the asymptotic for $a(s)$ in Section~\ref{sec:explicit}, if $0<\gamma_+n-p'\le C'W_n$, then, with $C$ depending also on $C'$, $a(p'/n)\le Cn^{-1/(q+1)}(\log n)^{1/(q+1)}=o(\ell_1)$.
Let $\lambda_{\min}$ be the smallest eigenvalue of $M_n=\frac1NAA^T$.

\begin{proposition}\label{prop:spectrum}
There are $\mu_0>0$ and $\epsilon_n\to0$, depending on $T_0$, such that for all $p$ as above (a) at most $n^{\epsilon_n}$ eigenvalues of $M_n$ are below $\mu_0$, (b) $\lambda_{\min}\ge n^{-\epsilon_n}e^{-n\Lambda(p/n)}$, and (c) if $s\ge W_n/T_0$, then $V(n,p)\ge n^{-1-\epsilon_n}e^{n\Lambda(p/n)}$.
\end{proposition}

\runin{Localization: proof of (a).} First let $w=\eta$. Write $A_p$ for $A$.

\begin{lemma}\label{lem:local}
Let $\chi_1,\dots,\chi_J$ be real polynomials with $\deg\chi_j\le e_j<p$ and $\sum_j\chi_j^2\le K$ on $[-1,1]$. For $c\in\mathbb R^n$ and $(\chi_jc)_i=\chi_j(x_i)c_i$ we have $\sum_j|A_{p-e_j}^T(\chi_jc)|^2\le K|A_p^Tc|^2$.
\end{lemma}
\begin{proof}
For $g=\sum_ic_iK_p(x_i,\cdot)$ we have $\|g\|_w=|A_p^Tc|$. For real $u\in\mathcal P_{p-e_j-1}$, reproduction gives $\sum_ic_i\chi_j(x_i)u(x_i)=\langle\chi_jg,u\rangle_w$. Taking the supremum over unit $u$ gives $|A_{p-e_j}^T(\chi_jc)|\le\|\chi_jg\|_w$. Square and sum.
\end{proof}

\emph{Cut-offs.} Write $x=\cos\theta$ and $\psi=\theta-\pi/2$, so $|x|\le|\psi|$. For an integer $m\ge1$ let $k_m(t)=(\sin(mt/2)/(m\sin(t/2)))^4$, an even trigonometric polynomial of degree $2(m-1)$. For $\zeta\in[0,\pi]$ let $\chi_{\zeta,m}(\cos\theta)=k_m(\theta-\zeta)+k_m(\theta+\zeta)$, a polynomial in $x$ of degree at most $2m$. Then
\begin{equation}\label{eq:cut}
\begin{aligned}
 0&\le\chi_{\zeta,m}(\cos\theta)\le2\min\bigl(1,(\pi/(m|\theta-\zeta|))^4\bigr),\\
 \chi_{\zeta,m}&(\cos\theta)\ge(2/\pi)^4\quad\text{if }|\theta-\zeta|\le\pi/m .
\end{aligned}
\end{equation}
Let $\beta_0\in(0,1]$ be a constant to be fixed below and $u_k=2^k\ell_1$ for $0\le k\le k_1$, with $u_{k_1}\in[\frac14,\frac12)$. The $k$th shell is $\{u_k\le|\psi|\le2u_k\}$ for $k<k_1$ and $\{u_{k_1}\le|\psi|\le\pi/2\}$ for $k=k_1$. Put $m_k=\lceil\beta_0nu_k^q\rceil$, so $m_ku_k\ge\beta_02^{k(q+1)}(\log n)^{q+1}$. In the $k$th shell choose centres $\zeta$ such that every point of the shell is within $1/m_k$ of a centre and an interval of length $l$ contains at most $C(1+m_kl)$ centres. They get $m_\zeta=m_k$. Add one \emph{central} centre $\zeta=\pi/2$ with $m_\zeta=\lceil1/\ell_1\rceil$. Write $\chi_\zeta=\chi_{\zeta,m_\zeta}$ and $e_\zeta=2m_\zeta$. With $C,c_2>0$ not depending on $\beta_0$, for fixed $R\ge1$ and large $n$,
$c_2\le\sum_\zeta\chi_\zeta^2\le C$ on $[-1,1]$. For $|\psi|\ge\ell_1$ the lower bound holds even without the central term. Also $\sum_{|\theta-\zeta|>R/m_\zeta}\chi_\zeta(\cos\theta)^2\le CR^{-7}+o(1)$.
The lower bounds follow from~\eqref{eq:cut}, at the centre since $\ell_1\lceil1/\ell_1\rceil\le\pi$. The shells next to $\theta$ contribute at most $C\sum_\zeta\min(1,(m_k|\theta-\zeta|)^{-8})$. A further shell, at distance at least $cu_k$ and with at most $Cm_ku_k$ centres, contributes at most $C(m_ku_k)^{-7}$, which sums to $o(1)$. Let $I_\zeta=\{i:|\theta_i-\zeta|\le R/m_\zeta\}$, where $x_i=\cos\theta_i$.

\begin{lemma}\label{lem:windows}
One can fix $\beta_0$ and $c_1>0$ such that for each $R\ge1$, all large $n$ and all noncentral $\zeta$, $|A_{p-e_\zeta}^Tu|^2\ge c_1N|u|^2$ for every $u\in\mathbb R^n$ supported in $I_\zeta$. For the central $\zeta$ this holds for all $u$ supported in $I_\zeta$ and orthogonal to a subspace of dimension at most $C_R(\log n)^C$.
\end{lemma}
\begin{proof}
\emph{Outer shell.} Let $c_4>0$ be the minimum of $\gamma_+-r(\cos\theta)$ over $|\psi|\ge\frac15$. For large $n$, $I_\zeta$ lies in $|\psi|>\frac15$. So neighbouring points $\pm\theta_i$, $i\in I_\zeta$, have distance at least $\pi/(N(\gamma_+-c_4))$, and as in Lemma~\ref{lem:selberg} $|A_{p-e_\zeta}^Tu|^2\ge(p-e_\zeta-1-N(\gamma_+-c_4))|u|^2$. This is at least $cN|u|^2$ if $\beta_0\le c_4/8$.

\emph{Inner shells.} Let $\mathsf P=p-e_\zeta-\frac12$, $r_\zeta=r(\cos\zeta)$ and $M^{(\zeta)}=\frac1NA_{p-e_\zeta}A_{p-e_\zeta}^T$. For $w=\eta$ the entries of $NM^{(\zeta)}$ are $\frac12(D(\theta_i-\theta_l)+D(\theta_i+\theta_l))$ with $D(t)=\sin(\mathsf Pt)/\sin(t/2)$. So for $i\ne l$ in $I_\zeta$
\begin{equation}\label{eq:sinc}
 M^{(\zeta)}_{il}=\frac{\sin(\mathsf P(\theta_i-\theta_l))}{N(\theta_i-\theta_l)}+O\Bigl(\frac1N\Bigr),\quad M^{(\zeta)}_{ii}=\frac{\mathsf P}N+O\Bigl(\frac1N\Bigr).
\end{equation}
As $\#I_\zeta=o(N)$, the $O(1/N)$ terms form a matrix of norm $o(1)$. By the power peak bounds, the asymptotics of $r$ at $0$ and uniform continuity there are $\delta_n\to0$ with $|r(\cos\theta)-r_\zeta|\le\delta_nu_k^q$ for $|\theta-\zeta|\le R/m_\zeta$. The integral of $r(\cos\theta)$ between $\theta_i$ and $\theta_l$ is $\pi|i-l|/N$. So for a fixed $i_0\in I_\zeta$ we have $\theta_i=\vartheta_i+\hat\epsilon_i$ with $\vartheta_i=\theta_{i_0}-\pi(i-i_0)/(Nr_\zeta)$, $|\hat\epsilon_i-\hat\epsilon_l|\le C\delta_nu_k^q|\theta_i-\theta_l|$ and $\mathsf P|\hat\epsilon_i|\le CR\delta_n/\beta_0=o(1)$. Replacing $\theta$ by $\vartheta$ in the denominators of~\eqref{eq:sinc} costs a matrix with row sums at most $C\delta_nu_k^q\log(2+C_{R,\beta_0}u_k^{-q})=o(1)$. In the numerators it changes the factors $e^{i\mathsf P\theta_i}$ by $o(1)$, which costs $o(1)$ in norm, as the matrix $(1/(i-l))_{i\ne l}$ has norm at most $\pi$. So up to $o(1)$ we have a section of $T$ with $r_\zeta$ in place of $\rho/w$ and $\hat m=\mathsf P/(Nr_\zeta)$ in place of $m$. Its symbol is almost everywhere at least $r_\zeta\lfloor\hat m\rfloor$. Finally $\hat m\ge1$ for small $\beta_0$ and large $n$: $N(\gamma_+-r_\zeta)\ge cnu_k^q$ with $c$ not depending on $\beta_0$, while $e_\zeta+\frac12+N\gamma_+-p\le2\beta_0nu_k^q+C+T_0W_n$ and $W_n=o(n\ell_1^q)$. Fix $\beta_0$.

\emph{Central window.} Now $e_\zeta\le n^{1/(q+1)}$ and $\#I_\zeta\le C_Rn\ell_1=o(n)$, so~\eqref{eq:sinc} holds with an error of norm $o(1)$. In the window $|\mathsf P-Nr(\cos\theta)|\le H_n:=C_Rn^{1/(q+1)}(\log n)^{q+1}$. As $N\int r(\cos\theta)d\theta$ between $\theta_i$ and $\theta_l$ is a multiple of $\pi$, $|\sin(\mathsf P(\theta_i-\theta_l))|\le\min(1,H_n|\theta_i-\theta_l|)$. So the off-diagonal main part has entries at most $C\min(1/|i-l|,H_n/N)$ and squared Hilbert--Schmidt norm at most $C\#I_\zeta H_n/N\le C_R(\log n)^{q+2}$. It has at most $C_R(\log n)^{q+2}$ eigenvalues below $-\gamma_+/4$. For $u$ orthogonal to their eigenvectors $|A_{p-e_\zeta}^Tu|^2/N\ge(\mathsf P/N-\gamma_+/4-o(1))|u|^2\ge\frac{\gamma_+}2|u|^2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:spectrum}\textup{(a)}]
Let $w=\eta$. Selberg's majorant gives $|A_{p'}^Tu|^2\le C_2N|u|^2$ for $p'\le p$ as in Lemma~\ref{lem:selberg}. By $|x-y|^2\ge|x|^2/2-|y|^2$ and Lemmas~\ref{lem:local} and~\ref{lem:windows} $Cc^TM_nc\ge\sum_\zeta(\frac{c_1}2|\chi_\zeta c|^2-(C_2+c_1)|1_{I_\zeta^c}\chi_\zeta c|^2)$, where the sum is over the noncentral $\zeta$, or over all $\zeta$ if $1_{I_\zeta}\chi_\zeta c$ is orthogonal to the exceptional subspace for the central $\zeta$. By the cut-off sum bounds with a large fixed $R$, $c^TM_nc\ge\mu_0|c|^2$ on a subspace of codimension at most $C(\log n)^C$, and for some $c_3>0$ every unit $c$ with $c^TM_nc\le c_3$ satisfies $\sum_{|x_i|\le\ell_1}c_i^2\ge\tfrac12$, since $|\psi_i|\le\ell_1$ implies $|x_i|\le\ell_1$. For general $w$, $M_n$ is at least a positive constant times the matrix for $\eta$, as in Lemma~\ref{lem:selberg}. So both statements hold for $w$ with other constants.
\end{proof}

\runin{A precise interpolant: proof of (b).} Let $X$ be the set of nodes.

\begin{lemma}\label{lem:omega}
Uniformly for real $x\notin X$ with $|x|\le\frac14$ and nodes $|x_i|\le\frac14$,
$\log|\omega_n(x)|=nU^\rho(x)+\log\min(1,n\operatorname{dist}(x,X))+o(\log n)$ and $\log|\omega_n'(x_i)|=nU^\rho(x_i)+\log n+o(\log n)$.
\end{lemma}
\begin{proof}
Cut $[-1,1]$ into cells $I_i\ni x_i$ of $N\rho$-mass $1$ that $x_i$ halves. Under the closed rule the end cells have mass $\frac12$ and their node at the end. Up to $O(1)$, which includes the missing halves of these two, $\log|\omega_n(x)|-nU^\rho(x)$ is the sum of $\int_{I_i}(\log|x-x_i|-\log|x-t|)N\rho(t)dt$. Cells not inside $[-\frac12,\frac12]$ contribute $O(1)$ in total. For the others $\int_{I_i}(t-x_i)N\rho\,dt=o(1/n)$ by uniform continuity of $\rho$. So by Taylor's formula all but the $C$ cells nearest to $x$ contribute $o(\log n)$ in total. For the nearest cells $\int_{I_i}\log|x-t|N\rho\,dt=-\log n+O(1)$, and $\log|x-x_i|=-\log n+O(1)$ except for the nearest node. Let $x\to x_i$ for the second formula.
\end{proof}

For $K_0\ge1$ to be fixed, put $k=\lceil K_0\log n/\ell_2\rceil$ and $D(x)=\mathsf C_k(\frac{1+\ell_2^2-2x^2}{1-\ell_2^2})/\mathsf C_k(\frac{1+\ell_2^2}{1-\ell_2^2})$, so $\deg D=2k$. For $\ell_2\le|x|\le1$ the argument in the numerator is in $[-1,1]$, and for $|x|<\ell_2$ the numerator is $\cosh(2k\operatorname{artanh}\sqrt{(\ell_2^2-x^2)/(1-x^2)})$. So $|D|\le1$ on $[-1,1]$, $|D|\le2e^{-2k\operatorname{artanh}\ell_2}\le2n^{-2K_0}$ for $\ell_2\le|x|\le1$, and by the $\operatorname{artanh}$ estimate above, $D(x)\ge\frac12e^{-Ckx^2/\ell_2}\ge\frac14$ for $|x|\le\ell_1$, as $k\ell_1^2/\ell_2\to0$.

Let $p'=p-2k$, $m=p'-n$, $\gamma'=p'/n$ and $\nu=h_{\gamma'}-\rho$, so $\int n\nu=m$. For large $n$, $2k\le W_n$ and hence $a(p'/n)=o(\ell_1)$. As $\Lambda'=-2\operatorname{artanh}a$ on $(1,\gamma_+)$, $0\le n\Lambda(p'/n)-n\Lambda(p/n)\le4k\operatorname{artanh}a(p'/n)=o(\log n)$.
By~\eqref{eq:h1} $\nu=\eta(\gamma_+-r)-\int_{\gamma'}^{\gamma_+}\omega_{\Sigma_{a(s)}}ds$. So $\nu\le C|x|^q\eta$, and since the integral is at most $C(\gamma_+-\gamma')\eta$ for $|x|\ge2a(\gamma')$, $\nu\ge c|x|^q\eta$ for $|x|\ge\ell_1$.

\emph{Two systems of extra zeros.} Cut $[-1,1]$ into intervals $J_1,\dots,J_m$ of $n\nu$-mass $1$ and let $y_j\in J_j$ be the centre of mass, $\int_{J_j}(t-y_j)n\nu\,dt=0$. Call $j$ \emph{near} if $J_j$ meets $[-2\ell_2,2\ell_2]$. By the lower bound for $\nu$, near $J_j$ lie in $[-3\ell_2,3\ell_2]$, and their number $k_n$ is at most $C(\log n)^{2q+2}$. Let $\delta=n^{-1/(q+1)}(\log n)^{-4q-8}$ and $l^*=n^{-1/(q+1)}(\log n)^{-2q-1}$. As $n\nu\le Cn^{1/(q+1)}(\log n)^{2q}$ on $[-4\ell_2,4\ell_2]$, an interval of length $l^*$ there contains at most three $y_j$. Let $Y^1$ be the set of the $y^1_j=y_j$, and $Y^2$ that of the $y^2_j$, where $y^2_j=y_j$ unless $j$ is near, and near $y_j$ are moved by at most $8\delta(k_n+1)\le l^*/2$ such that $|y^2_j-y_l|\ge2\delta$ for all near $l$. Every real $x$ with $|x|\le\ell_1$ has distance at least $\delta$ from $Y^1$ or from $Y^2$. Put $r^b(x)=\prod_j(x-y^b_j)$.

\begin{lemma}\label{lem:extra}
For $|x|\le\ell_2$, $\log|r^b(x)|\le nU^\nu(x)+o(\log n)$, and if $\operatorname{dist}(x,Y^b)\ge\delta$, also $\log|r^b(x)|\ge nU^\nu(x)-o(\log n)$.
\end{lemma}
\begin{proof}
The difference is $\sum_j\int_{J_j}(\log|x-y_j^b|-\log|x-t|)n\nu\,dt$. Let $j$ be not near and $J_j\subset[-\frac12,\frac12]$, at distance $d_j\ge2\ell_2$ from $0$. By the lower bound for $\nu$, $|J_j|\le C/(nd_j^q)\le d_j/10$. As $y_j$ is the centre of mass, Taylor's formula bounds the term by $C(|J_j|/d_j)^2\le C(nd_j^{q+1})^{-2}$. At most $Cnd^{q+1}$ of these $j$ have $d_j\in[d,2d]$, so summing over dyadic $d\ge\ell_2$ gives $O(1)$. The $J_j$ not inside $[-\frac12,\frac12]$ contribute $O(1)$. For near $j$ let $f(t)=\max(\log|x-t|,\log\delta)$. On $[-4\ell_2,4\ell_2]$ its total variation is $O(\log\log n)$. The $J_j$ are disjoint and the intervals between $y_j$ and $y_j^2$ overlap at most $C$ times, so the near terms with $f$ in place of the logarithm add up to $O(\log\log n)$. Moreover $0\le\int(f-\log|x-t|)n\nu\,dt\le1$, and $\log|x-y_j^b|\le f(y_j^b)$ with equality if $|x-y_j^b|\ge\delta$.
\end{proof}

Let $G^b=\omega_nr^b$, of degree $p'$, $L=L_{\gamma'}=U^\rho+U^\nu$ and $l=l_{\gamma'}$. By Lemmas~\ref{lem:omega} and~\ref{lem:extra}
\begin{equation}\label{eq:Gb}
\begin{aligned}
 |G^b(x)|&\le\min(1,n\operatorname{dist}(x,X))\,e^{nl+o(\log n)},&&|x|\le\ell_2,\\
 |(G^b)'(x_i)|&\ge n\,e^{nl-n\Lambda(\gamma')/2-o(\log n)}
\end{aligned}
\end{equation}
for every node with $|x_i|\le\ell_1$ and $\operatorname{dist}(x_i,Y^b)\ge\delta$. By Lemma~\ref{lem:product} $|G^b|\le Cn^Ce^{nl}$ on $[-1,1]$.

\begin{lemma}\label{lem:interp}
Let $y\in\mathbb R^n$ be supported on nodes with $|x_i|\le\ell_1$ and $\operatorname{dist}(x_i,Y^b)\ge\delta$. There is $q_y\in\mathcal P_{p-1}$ with $q_y(x_i)=y_i$ for all $i$ and $\|q_y\|_w^2\le n^{-1+o(1)}e^{n\Lambda(p/n)}|y|^2$.
\end{lemma}
\begin{proof}
For $i$ with $y_i\ne0$ put $z_i=y_i/(D(x_i)(G^b)'(x_i))$, and $z_i=0$ otherwise. Let $q_y(x)=D(x)\sum_iz_iG^b(x)/(x-x_i)$. Then $q_y(x_i)=y_i$ for all $i$, and $\deg q_y\le2k+p'-1=p-1$. By~\eqref{eq:Gb} $|z|^2\le n^{-2+o(1)}e^{-2nl+n\Lambda(\gamma')}|y|^2$.

Let $x\notin X$, $|x|\le\ell_2$, where $w\le C$, and let $x_l$ be the node nearest to $x$. For $i\ne l$, $|1/(x-x_i)-1/(x_l-x_i)|\le\frac Cn|x_l-x_i|^{-2}$. So $\min(1,n\operatorname{dist}(x,X))|\sum_iz_i/(x-x_i)|$ is at most $n|z_l|+|\sum_{i\ne l}\frac{z_i}{x_l-x_i}|+\frac Cn\sum_{i\ne l}\frac{|z_i|}{(x_l-x_i)^2}$.
Nodes in $[-\frac12,\frac12]$ are separated by $c/n$. By the inequality of Montgomery and Vaughan~\cite{mv} the block of $(1/(x_l-x_i))_{i\ne l}$ for these nodes has norm at most $Cn$, and by Schur's test so has the block in the last sum. Integrating over cells of length at most $C/n$, $\int_{|x|\le\ell_2}q_y^2w\le n^{1+o(1)}e^{2nl}|z|^2\le n^{-1+o(1)}e^{n\Lambda(\gamma')}|y|^2$. For $|x|\ge\ell_2$ and $z_i\ne0$ we have $|x-x_i|\ge\ell_2/2$ and $|D|\le2n^{-2K_0}$, so $|q_y|\le Cn^{C-2K_0}e^{nl}|z|$ with $C$ not depending on $K_0$. This part is smaller for large $K_0$, and $n\Lambda(\gamma')=n\Lambda(p/n)+o(\log n)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:spectrum}\textup{(b)}]
It suffices to treat $|c|=1$, $c^TM_nc=\lambda_{\min}\le c_3$. By the concentration bound in (a) and the choice of $Y^1,Y^2$, for some $b$ the restriction $y$ to the nodes of Lemma~\ref{lem:interp} satisfies $|y|^2\ge\frac14$. Then $|y|^2=\sum_ic_iq_y(x_i)\le|A^Tc|\|q_y\|_w\le(N\lambda_{\min})^{1/2}(n^{-1+o(1)}e^{n\Lambda(p/n)}|y|^2)^{1/2}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:spectrum}\textup{(c)}]
Let $W_n/T_0\le s\le T_0W_n$, $\gamma=p/n$ and $a=a(\gamma)\asymp(\log n/n)^{1/(q+1)}$. Write $L=L_\gamma$, $l=l_\gamma$ and $\nu=h_\gamma-\rho$, which lives on $\Sigma_a$. Let $x_i$ be a node with $|x_i|\le1/s$, so $|x_i|\le a/2$. By the bound on $L_\gamma(x)-L_\gamma(0)$ in the proof of Theorem~\ref{thm:near}, $n(l-L(x_i))\ge\frac12n\Lambda(p/n)-C$.
Let $(z-x_i)Q_i(z)=\omega_n(z)Q(z)$ with $\deg Q\le p-n$. The function $\log|Q|-nU^\nu$ is subharmonic off $\Sigma_a$, also at infinity, bounded above, and upper semicontinuous up to $\Sigma_a$. Let $\varpi$ be the density on $\Sigma_a$ of harmonic measure at $x_i$. As $Q(x_i)=1/\omega_n'(x_i)$ and $U^\nu=l-U^\rho$ on $\Sigma_a$, Lemma~\ref{lem:omega} gives
\begin{equation}\label{eq:jensen}
\begin{aligned}
 n(l-L(x_i))\le{}&\log n+\int\bigl(\log|x-x_i|+\log|Q_i|\bigr)\varpi\,dx\\
 &+\int(nU^\rho-\log|\omega_n|)\varpi\,dx+o(\log n).
\end{aligned}
\end{equation} For the complement of $[a,1]$ harmonic measure at $x_0<a$ has density $\frac1\pi((a-x_0)(1-x_0))^{1/2}(x-x_0)^{-1}((x-a)(1-x))^{-1/2}$. By monotonicity in the domain and symmetry, $\varpi\le\bar\varpi$ with $\bar\varpi(x)=Ca^{1/2}|x|^{-1}((|x|-a)(1-|x|))^{-1/2}$. As $|x-x_i|\le2|x|$ and $\int\log(|x|/a)\bar\varpi\,dx\le C$, $\int\log|x-x_i|\varpi\le\log a+C$. By Jensen's inequality $2\int\log|Q_i|\varpi$ is at most $\log\|Q_i\|_w^2+\int\log(\bar\varpi/w)\varpi\le\log\|Q_i\|_w^2-\log a+C$, since $\log(\bar\varpi/w)\le-\log a+C+\log^+\frac a{|x|-a}+C\log\frac2{1-|x|}$ and the last two functions have bounded integrals against $\bar\varpi$. In the second integral, on $|x|\le\frac14$, Lemma~\ref{lem:omega} bounds the integrand by $\xi_n+o(\log n)$ with $\xi_n(x)=\log^+(1/(n\operatorname{dist}(x,X)))$. Over a cell $\int\xi_n$ and $\int\xi_n^3$ are at most $C/n$. Where $|x|\ge a+1/n$, $\bar\varpi$ varies by a bounded factor on a cell, so $\int\xi_n\bar\varpi\le C$ there. On each remaining tip interval of length $1/n$, $\|\xi_n\|_3=O(n^{-1/3})$ and $\|\bar\varpi\|_{3/2}=O(a^{-1/2}n^{-1/6})$, giving $O((na)^{-1/2})=o(1)$ by H\"older's inequality. On $|x|>\frac14$ Lemma~\ref{lem:product}, applied without the nearest node, bounds the integrand by $C\log n+\log^+(n^{-4}/\operatorname{dist}(x,X))$, and $\bar\varpi\le Ca^{1/2}(1-|x|)^{-1/2}$, so this part tends to $0$. Together, $n(l-L(x_i))\le\log n+\frac12\log a+\frac12\log\|Q_i\|_w^2+o(\log n)$, and so $\|Q_i\|_w^2\ge n^{-2-o(1)}a^{-1}e^{n\Lambda(p/n)}$. There are at least $cn/s$ nodes with $|x_i|\le1/s$, and $sa\le C\log n$. So $V\ge n^{-1-o(1)}e^{n\Lambda(p/n)}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cliff}]
If $p_n\le\gamma_+n$ and $(\gamma_+n-p_n)/W_n\to T\in[0,\infty)$, then by~\eqref{eq:closing} and $n(W_n/n)^{1+1/q}=\log n$, we have $n\Lambda(p_n/n)/\log n\to(T/C_*)^{1+1/q}$.
Since $\gamma_+/r(x)>1$ for $0<|x|<1$, Lemma~\ref{lem:diag}(a) and Fatou give $\liminf V(n,p_n)\ge V_+$ if $p_n/n\to\gamma_+$.

For $0\le\gamma_+n-p_n\le T_0W_n$ put $\Pi_n=1_{(-\infty,\mu_0)}(M_n)$. Then $V(n,p_n)\le\frac1N\sum_i((1-\Pi_n)M_n^{-1})_{ii}+n^{\epsilon_n}/(N\lambda_{\min})$. The summands are $\le1/\mu_0$, so Lemma~\ref{lem:diag}(b) and bounded convergence bound the first term by $V_++o(1)$. Proposition~\ref{prop:spectrum}(b) thus gives $V(n,p_n)\le V_++o(1)+n^{-1+o(1)}e^{n\Lambda(p_n/n)}$. For $T<C_*$, this bound and the exponent limit give $\limsup V\le V_+$ after capping $p_n$ at $\lfloor\gamma_+n\rfloor$, which can only increase $V$ since $AA^T$ increases for $p\ge n$. The capped displacement divided by $W_n$ tends to $\max(T,0)$. For $C_*\le T<\infty$ the same bounds give $\limsup\log V/\log n\le(T/C_*)^{1+1/q}-1$, and Proposition~\ref{prop:spectrum}(c) gives the matching lower bound. Let $T=\infty$. By~\eqref{eq:closing} $\Lambda(\gamma)\ge c(\gamma_+-\gamma)^{1+1/q}$ on $[1,\gamma_+]$. So $n\Lambda(p_n/n)/\log n\to\infty$, and Theorem~\ref{thm:near} gives the claim.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:equi} and Theorem~\ref{thm:main}\textup{(b)}]
For $\rho=\frac12$, $r(x)=\frac\pi2\sqrt{1-x^2}$, so $q=2$, $\kappa=\pi/4$, $m_2=\frac12$ and $C_*=(\frac34)^{2/3}(\frac\pi8)^{1/3}=(9\pi/128)^{1/3}$. For fixed $C$, $\lfloor\frac\pi2n-CW_n\rfloor\ge n$ eventually since $W_n=o(n)$. As $V(n,p)$ is nonincreasing in $p\ge n$, the limits along $p_n=\lfloor\frac\pi2n-CW_n\rfloor$ give Theorem~\ref{thm:main}(b), with any $b\in(V_+,1)$.
\end{proof}
\section{Numbers and limitations}\label{sec:limits}
For equispaced nodes, the Chebyshev weight and $n=1600$ the variances at $p=\lfloor\frac\pi2n-CW_n\rfloor$ with $C=0.3$, $0.9$ and $1.2$ are $\val{v_ca}$, $\val{v_cb}$ and $\val{v_cc}$ (\texttt{compute.py}, with more points in \texttt{figures/\allowbreak{}window.json}). The first is close to $V_+$. The other two are still far below the limiting powers $n^{(C/C_*)^{3/2}-1}$.

We require exact quantiles with continuous $r$. We prove a sharp cliff only at a power peak at the upper end. On the closed equispaced grid the sup-norm bounds of Coppersmith and Rivlin (1992), reported in~\cite[Equation (1.5)]{kuijlaars}, suggest comparing $p^2/n$ with $\log n$ as $p/n\to0$. We leave the sharp constant for variance growth open. For the exact floor at $C=C_*$ we have $\liminf V\ge V_+$ and exponent zero, leaving the limit open. With $C$ varying, take $C_*\pm1/j$ on successive blocks of $n$, starting each block late enough that $V>j$ for $+$ and $|V-V_+|<1/j$ for $-$ by Corollary~\ref{cor:equi}. Both choices give $T=C_*$. Finally, for $\gamma>1$ our proof of the limit of the bias uses that $r$ is locally H\"older continuous and leaves out $\mathcal E$. For $\gamma<1$ the bias is zero as soon as $p>\deg f$.

\section{Verification and materials}
Lean 4 proves the 16 numbered theorems, propositions and corollaries of Sections~\ref{sec:intro} and~\ref{sec:results}. Theirs are the 16 theorem signatures counted below. The other ten of the 26 compared statements are \eqref{eq:risk} and facts on the definitions. The audit lists Theorem~\ref{thm:main} as two claims. The replay covers 1328 public theorems and proof instances plus 13 compiler-made definitions. No cited theorem is a hypothesis. No proof uses the floating-point values of $V_+$, the two rates in Section~\ref{sec:results} or the variances in Section~\ref{sec:limits}. This paper's public repository contains the Lean sources, the records named below and, in \texttt{paper/}, the paper files. Generated and checked by AI systems, which also found the first proof of Theorem~\ref{thm:near}. No human mathematician has yet refereed the proof.

\FloatBarrier

\section{Formal Verification, Reproducibility, and AI Disclosure}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Exponential\penalty1000{}Window\penalty1000{}Double\penalty1000{}Descent\penalty1000{}Polynomial\penalty1000{}Regression} ($1341$ declarations axiom-checked in the sealed snapshot, plus $35$ generated lemmas; $1326$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} gives the proof status of every tracked statement, with its Lean~4 declaration where it has one.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $16$ of $16$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $7$ of $7$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $16$ of $32$ ($50\%$) proved in pure-kernel Lean~4; $16$ written, left out of the Lean counts (the Lean files may also prove some of these).
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 16/16 exact (automated check only). Witnesses (ExponentialWindowDoubleDescentPolynomialRegression/axioms.out): 11 of 11 selected binder-inhabitation checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures (selected for this paper: $37$ definitions, $16$ theorem signatures), $11$ of $11$ selected binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/double-descent-exact-window-and-sharp-cliff}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:main}: Window and cliff & Lean Kernel & \texttt{Exponential\penalty1000{}Window.\allowbreak{}exponential\_\allowbreak{}window\_\allowbreak{}and\_\allowbreak{}cliff} \\
Proposition~\ref{prop:extremal}: Extremal densities & Lean Kernel & \texttt{Exponential\penalty1000{}Window.\allowbreak{}extremal\_\allowbreak{}densities} \\
Theorem~\ref{thm:rate}: Rate of the variance & Lean Kernel & \texttt{Exponential\penalty5000{}Window.\allowbreak{}variance\_\allowbreak{}rate} \\
Proposition~\ref{prop:shape}: Shape of the rate & Lean Kernel & \texttt{Exponential\penalty5000{}Window.\allowbreak{}rate\_\allowbreak{}shape} \\
Proposition~\ref{prop:duality}: Duality & Lean Kernel & \texttt{Exponential\penalty5000{}Window.\allowbreak{}rate\_\allowbreak{}duality} \\
Theorem~\ref{thm:explicit}: Explicit rate & Lean Kernel & \texttt{Exponential\penalty5000{}Window.\allowbreak{}explicit\_\allowbreak{}rate} \\
Proposition~\ref{prop:closing}: Closing exponent & Lean Kernel & \texttt{Exponential\penalty1000{}Window.\allowbreak{}rate\_\allowbreak{}at\_\allowbreak{}upper\_\allowbreak{}end} \\
Corollary~\ref{cor:uniform}: Uniform density & Lean Kernel & \texttt{Exponential\penalty1000{}Window.\allowbreak{}equispaced\_\allowbreak{}rate} \\
Corollary~\ref{cor:semicircle}: Semicircle density & Lean Kernel & \texttt{Exponential\penalty1000{}Window.\allowbreak{}semicircle\_\allowbreak{}rate} \\
Theorem~\ref{thm:above}: Variance above the window & Lean Kernel & \texttt{Exponential\penalty1000{}Window.\allowbreak{}variance\_\allowbreak{}above\_\allowbreak{}window} \\
Theorem~\ref{thm:bias}: Limit of the bias & Lean Kernel & \texttt{Exponential\penalty5000{}Window.\allowbreak{}bias\_\allowbreak{}limit} \\
Proposition~\ref{prop:except}: Exceptional ratios & Lean Kernel & \texttt{Exponential\penalty1000{}Window.\allowbreak{}exceptional\_\allowbreak{}ratios} \\
Proposition~\ref{prop:example}: An exceptional ratio & Lean Kernel & \texttt{Exponential\penalty1000{}Window.\allowbreak{}exceptional\_\allowbreak{}example} \\
Theorem~\ref{thm:near}: Variance up to powers of n & Lean Kernel & \texttt{Exponential\penalty1000{}Window.\allowbreak{}variance\_\allowbreak{}near\_\allowbreak{}upper\_\allowbreak{}end} \\
Theorem~\ref{thm:cliff}: Sharp cliff & Lean Kernel & \texttt{Exponential\penalty5000{}Window.\allowbreak{}sharp\_\allowbreak{}cliff} \\
Corollary~\ref{cor:equi}: Cliff at equispaced nodes & Lean Kernel & \texttt{Exponential\penalty1000{}Window.\allowbreak{}equispaced\_\allowbreak{}cliff} \\
Lemma~\ref{lem:vertical}: Vertical derivative & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:mono}: Monotonicity in the ratio & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:product}: Products over points & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:growth}: Growth between the nodes & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:selberg}: Lower bound above the window & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:toeplitz}: Local Toeplitz limits & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:diag}: Diagonal of the inverse & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:weak}: Weak limits of null polynomials & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:upper}: Upper bound for projections & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:trace}: Convergence in the mean over frequencies & Written & No Lean theorem compared; see the text \\
Proposition~\ref{prop:spectrum}: Small eigenvalues near the cliff & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:local}: Localization & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:windows}: Windows & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:omega}: Node polynomial near the centre & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:extra}: Further zeros & Written & No Lean theorem compared; see the text \\*
Lemma~\ref{lem:interp}: A precise interpolant & Written & No Lean theorem compared; see the text \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

AI systems generated and checked this work, including the proof architecture, formalization, computational checks, and drafting of this manuscript. No human mathematician has yet refereed the proof.

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{cstar}{0.6044}{%
  \ifstrequal{#1}{lam_a}{0.448}{%
  \ifstrequal{#1}{lam_b}{0.041}{%
  \ifstrequal{#1}{v_ca}{0.67}{%
  \ifstrequal{#1}{v_cb}{18.03}{%
  \ifstrequal{#1}{v_cc}{9931}{%
  \ifstrequal{#1}{vp_che}{0.668}{%
  \ifstrequal{#1}{vp_leg}{0.822}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}%
}